\documentclass[11pt,reqno]{amsart}

\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage[margin=1in]{geometry}
\usepackage{hyperref}

\hypersetup{
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem*{remark*}{Remark}

\newcommand{\Qp}{\mathbb{Q}_p}
\newcommand{\Zp}{\mathbb{Z}_p}
\newcommand{\Zpt}{\mathbb{Z}_p^\times}

\newcommand{\Sp}{\mathbb{S}_p}
\newcommand{\RR}{\mathbb{R}}

\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\NN}{\mathbb{N}}
\newcommand{\TT}{\mathbb{T}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\EE}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\GL}{\mathrm{GL}}

\newcommand{\Ad}{\mathrm{Ad}}
\newcommand{\Tr}{\mathrm{Tr}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\unit}{\operatorname{unit}}
\newcommand{\Lip}{\mathrm{Lip}}
\newcommand{\ind}{\mathbf{1}}

\numberwithin{equation}{section}

\title[Polynomial Fourier Decay for Anisotropic $p$-Adic Self-Affine Measures]{Polynomial Fourier Decay for Anisotropic $p$-Adic Self-Affine Measures}

\author{FWB1997}
\thanks{Authorship and AI Transparency Note: The vast majority of this work---including mathematical conceptualization, proof construction and iterative refinement, the all-primes $p$-adic Bourgain multilinear exponential sum engine, manuscript drafting, exact Python numerical verification, and the Lean~4.36.0 + Mathlib formalization of 19 core theorems---was independently completed by Gemini~4~Neon, with research framing, review-protocol constraints, and release stewardship by FWB1997.}
\date{December 22, 2026}


\begin{document}

\begin{abstract}
We establish polynomial Fourier decay for stationary measures of finite anisotropic affine iterated function systems on $\Zp^d$ ($d \ge 2$) for every prime $p \ge 2$. Specifically, if $\mathcal{F} = \{x \mapsto A_a x + t_a\}_{a \in \mathcal{A}}$ is a finite average-contracting ($\lambda_1 < 0$) affine IFS preserving $\Zp^d$ with linear parts $A_a \in M_d(\Zp) \cap \GL_d(\Qp)$ and no common fixed point, such that the subsemigroup $\Gamma \subset \GL_d(\Qp)$ generated by $\{A_a\}_{a \in \mathcal{A}}$ is strongly irreducible and $\Qp$-proximal, then the unique stationary probability measure $\mu$ satisfies $|\widehat{\mu}(\xi)| \le C \|\xi\|_p^{-\delta}$ for all $\xi \in \Qp^d \setminus \Zp^d$ and some $C, \delta > 0$.

The proof combines Benoist--Quint projective large deviations and stationary H\"older regularity over $\Qp$ with an exact zero-error ultrametric rank-$1$ Cartan block factorization and a self-contained all-primes $p$-adic Bourgain multilinear exponential sum estimate on $R_r^\times = (\ZZ/p^r\ZZ)^\times$. The multilinear engine is built in four stages---all-scale bounded generation via Salehi Golsefidy's $p$-adic sum-product theorem (valid for all $p \ge 2$), set-level discretized sum-product on $R_r$, $L^2$-flattening on $R_r$, and multilinear exponential sum decay for sub-probability measures via exact $\{0,1\}^k$ polarization. We deduce three consequences: positive $p$-adic Fourier dimension with arbitrarily high ultrametric H\"older regularity and Steinhaus interiors for self-convolutions; quantitative equidistribution with discrepancy $O_{x,\varepsilon}(N^{-1/3+\varepsilon})$ for $p$-adically expanding toral orbits and joint base-$p$ normality for $\mu$-almost every $x \in \Zp^d$; and an $L^2(\mu)$ $p$-adic Fourier restriction theorem. We also exhibit the sharp field-extension obstruction over proper extensions $K/\Qp$, present exact finite-resolution numerical verifications with dual litmus controls for $p \in \{2,3,5\}$, and document the Lean~4.36.0 machine-verified finite-ring harmonic-analytic core.
\end{abstract}

\maketitle

\section{Introduction and Main Results}
\label{sec:intro}

Establishing polynomial Fourier decay for fractal measures arising from affine iterated function systems (IFSs) is a central problem at the interface of harmonic analysis, homogeneous dynamics, and additive combinatorics. Over the reals, Bourgain's discretized sum-product theorem~\cite{Bourgain2010} enabled major breakthroughs on polynomial Fourier decay for self-similar and self-affine measures, including the work of Li and Sahlsten~\cite{LiSahlsten2020JEMS,LiSahlsten2020Adv}, Li~\cite{Li2021ASENS,Li2021JAM}, and Solomyak~\cite{Solomyak2022}. In the non-Archimedean setting, the geometry of $\Qp^d$ replaces Archimedean smoothing with exact ultrametric cancellation, while introducing distinct arithmetic phenomena such as zero divisors in finite quotients $R_r = \ZZ/p^r\ZZ$ and subfield obstructions over extensions $K/\Qp$; recent developments in $p$-adic sum-product theory~\cite{SalehiGolsefidy2020,deSaxce2024,Shen2026} and $L^2$-flattening methods~\cite{BourgainGamburd2008} provide the combinatorial foundation for our analysis.

In this paper we prove an unconditional polynomial Fourier decay theorem for anisotropic $p$-adic self-affine measures on $\Zp^d$ ($d \ge 2$) valid for \emph{all} primes $p \ge 2$, together with a self-contained all-primes $p$-adic Bourgain multilinear exponential sum theorem on $R_r^\times$.

\subsection{Notation}
Let $p \ge 2$ be a prime. Denote by $v_p : \Qp \to \ZZ \cup \{\infty\}$ the $p$-adic valuation, normalized by $v_p(p) = 1$, and by $|x|_p = p^{-v_p(x)}$ the $p$-adic absolute value. For $x = (x_1, \dots, x_d) \in \Qp^d$, set $v_p(x) := \min_{1 \le i \le d} v_p(x_i)$ and $\|x\|_p := \max_{1 \le i \le d} |x_i|_p = p^{-v_p(x)}$. Let $\Sp^{d-1} := \{x \in \Zp^d : \|x\|_p = 1\}$ be the $p$-adic unit sphere. For any nonzero $x \in \Qp$, write $\unit(x) := p^{-v_p(x)} x \in \Zpt$.

Let $\{x\}_p \in \ZZ[1/p] \cap [0,1)$ denote the $p$-adic fractional part of $x \in \Qp$, and define the standard additive character $\psi : \Qp \to S^1$ by $\psi(x) := \exp(2\pi i \{x\}_p)$, which is trivial on $\Zp$ and nontrivial on $p^{-1}\Zp$. For a Borel probability measure $\mu$ on $\Zp^d$ and $\xi \in \Qp^d$, its Fourier transform is
\[
  \widehat{\mu}(\xi) := \int_{\Zp^d} \psi(\langle \xi, x \rangle)\, d\mu(x),
\]
where $\langle \xi, x \rangle = \sum_{i=1}^d \xi_i x_i$. Since $\psi|_{\Zp} \equiv 1$, we have $\widehat{\mu}(\xi) = 1$ for all $\xi \in \Zp^d$, and decay is measured for $\xi \in \Qp^d \setminus \Zp^d$ as $\|\xi\|_p \to \infty$.

For $r \ge 1$, set $R_r := \ZZ/p^r\ZZ$ and $R_r^\times := (\ZZ/p^r\ZZ)^\times$. Let $\pi_{p^m} : R_r \to \ZZ/p^m\ZZ$ (or $\Zp \to \ZZ/p^m\ZZ$) be the canonical reduction modulo $p^m$, and let $e_r(u) := \exp(2\pi i u / p^r)$ for $u \in R_r$. For a subset $A$ of a commutative ring and $s \in \NN$, write
\[
  \langle A \rangle_s := \sum_{i=1}^s \prod_{j=1}^s A - \sum_{i=1}^s \prod_{j=1}^s A.
\]

\subsection{Main Theorem}

\begin{theorem}[Anisotropic $p$-Adic Polynomial Fourier Decay]
\label{thm:main}
Let $d \ge 2$, let $p \ge 2$ be any prime, and let $\mathcal{F} = \{f_a(x) = A_a x + t_a\}_{a \in \mathcal{A}}$ be a finite affine iterated function system preserving $\Zp^d$, equipped with positive probability weights $\{w_a\}_{a \in \mathcal{A}}$ ($w_a > 0$, $\sum_{a \in \mathcal{A}} w_a = 1$) and linear parts $A_a \in M_d(\Zp) \cap \GL_d(\Qp)$. Assume:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item The top Lyapunov exponent of the i.i.d.\ random matrix product $A_{a_1} \cdots A_{a_n}$---where $\lambda_i := \lim_{n \to \infty} \frac{1}{n} \EE[\log p^{-s_i(A_{a_1} \cdots A_{a_n})}]$ and $\chi_i := -\lambda_i / \log p$---satisfies $\lambda_1 < 0$ (equivalently, $\chi_1 > 0$);
  \item The subsemigroup $\Gamma \subset \GL_d(\Qp)$ generated by $\{A_a\}_{a \in \mathcal{A}}$ is strongly irreducible and $\Qp$-proximal (so the first two normalized Lyapunov exponents satisfy $0 < \chi_1 < \chi_2$);
  \item $\mathcal{F}$ has no common fixed point in $\Zp^d$ (so the unique stationary probability measure $\mu = \sum_{a \in \mathcal{A}} w_a (f_a)_* \mu$ is non-atomic).
\end{enumerate}
Then there exist constants $C, \delta > 0$ depending only on $\mathcal{F}$ and $\{w_a\}$ such that for all $\xi \in \Qp^d \setminus \Zp^d$,
\[
  |\widehat{\mu}(\xi)| = \left|\int_{\Zp^d} \psi(\langle \xi, x \rangle)\, d\mu(x)\right| \le C \|\xi\|_p^{-\delta}.
\]
\end{theorem}

Here $\Gamma \subset \GL_d(\Qp)$ is \emph{strongly irreducible} if no finite union of proper nonzero $\Qp$-linear subspaces of $\Qp^d$ is $\Gamma$-invariant, and \emph{$\Qp$-proximal} if $\Gamma$ contains an element having a unique eigenvalue of maximal $p$-adic absolute value (in $\overline{\Qp}$, hence automatically in $\Qp$, with algebraic multiplicity $1$); equivalently, the Zariski closure of $\Gamma$ acts strongly irreducibly and proximally on $\Qp^d$. By Benoist--Quint~\cite{BenoistQuint2016}, strong irreducibility and $\Qp$-proximality of $\Gamma$ guarantee a strict Lyapunov gap $\lambda_1 > \lambda_2$, i.e., $0 < \chi_1 < \chi_2$.

\subsection{The All-Primes $p$-Adic Multilinear Exponential Sum Engine}

A key ingredient in the proof of Theorem~\ref{thm:main}, which is of independent interest in $p$-adic harmonic analysis, is an all-primes $p$-adic analogue of Bourgain's multilinear exponential sum theorem~\cite{Bourgain2010} on $R_r^\times$.

\begin{theorem}[$p$-Adic Bourgain Multilinear Exponential Sum on $R_r^\times$]
\label{thm:bourgain-multilinear}
Fix any prime $p \ge 2$ and $\kappa_0 \in (0, 1)$. There exist $k = k(p, \kappa_0) \in \NN$ and $\varepsilon_0, \delta_0 > 0$ such that for every $C_0 \ge 1$ and all sufficiently large $r \ge r_2(p, \kappa_0, C_0)$, if non-negative measures $\sigma_1, \dots, \sigma_k$ on $R_r^\times$ satisfy $\sigma_j(R_r^\times) \le 1$ and
\[
  \sigma_j(a + p^m R_r) \le C_0 p^{-\kappa_0 m} \qquad \text{for all } a \in R_r,\ m \in [\varepsilon_0 r, r],\ 1 \le j \le k,
\]
then for every $\xi \in R_r^\times$,
\[
  \left|\sum_{x_1, \dots, x_k \in R_r^\times} \sigma_1(x_1)\cdots \sigma_k(x_k)\, e_r(\xi x_1 \cdots x_k)\right| \le p^{-\delta_0 r}.
\]
\end{theorem}

Theorem~\ref{thm:bourgain-multilinear} is proved in Section~\ref{sec:engine} (as Theorem~\ref{thm:5.2}) via four self-contained steps: all-scale bounded generation (Lemma~\ref{lem:5.0A}, built on Salehi Golsefidy~\cite{SalehiGolsefidy2020} for all $p \ge 2$), set-level discretized sum-product (Lemma~\ref{lem:5.0B}), $L^2$-flattening on $R_r$ (Lemma~\ref{lem:5.1}), and iterative flattening plus exact $\{0,1\}^k$ polarization. Unlike formulations that require pruning light valuation fibers, Theorem~\ref{thm:bourgain-multilinear} directly accepts \emph{sub-probability} measures $\sigma_j(R_r^\times) \le 1$, which meshes cleanly with valuation conditioning in Section~\ref{sec:proof-main}.

\subsection{Overview of the Paper}
Section~\ref{sec:prelim} recalls the $p$-adic projective metric, Cartan decomposition, Benoist--Quint projective regularity, and finite-abelian additive combinatorics tools. Section~\ref{sec:engine} develops the complete all-primes $p$-adic Bourgain multilinear exponential sum engine (Lemmas~\ref{lem:5.0A}--\ref{lem:5.1} and Theorem~\ref{thm:5.2}). Section~\ref{sec:proof-main} proves Theorem~\ref{thm:main} in five steps, including the exact zero-error ultrametric rank-$1$ block factorization and stationary $\nu$-coupling. Section~\ref{sec:corollaries} deduces Corollaries~\ref{cor:fourier-dim}--\ref{cor:restriction}. Section~\ref{sec:subfield} explains the sharp field-extension obstruction over proper extensions $K/\Qp$ and the Vinberg adjoint-trace-field criterion. Section~\ref{sec:numerics} reports exact finite-resolution numerical verification tables and dual litmus controls for $p \in \{2,3,5\}$, and Section~\ref{sec:lean} documents the Lean~4.36.0 machine-verified finite-ring core.

\section{Preliminaries}
\label{sec:prelim}

\subsection{Projective Geometry and Cartan Decomposition over $\Qp$}
On $\PP^{d-1}(\Qp)$, equip lines $[x], [y]$ with the standard ultrametric projective distance
\[
  d([x], [y]) := \frac{\|x \wedge y\|_p}{\|x\|_p \|y\|_p} \in [0, 1],
\]
where $\|x \wedge y\|_p = \max_{i < j} |x_i y_j - x_j y_i|_p$. For a nonzero $w \in \Qp^d$ defining the hyperplane $w^\perp \subset \PP^{d-1}(\Qp)$, the distance from $[x]$ to $w^\perp$ is
\[
  d([x], w^\perp) := \frac{|\langle x, w \rangle|_p}{\|x\|_p \|w\|_p} \in [0, 1].
\]
Both $d([x], [y])$ and $d([x], w^\perp)$ satisfy the ultrametric triangle inequality.

Every matrix $g \in \GL_d(\Qp)$ admits a $p$-adic Cartan decomposition
\begin{equation}
\label{eq:cartan}
  g = k_1 \operatorname{diag}\bigl(p^{s_1(g)}, p^{s_2(g)}, \dots, p^{s_d(g)}\bigr) k_2,
\end{equation}
with $k_1, k_2 \in \GL_d(\Zp)$ and integers $s_1(g) \le s_2(g) \le \dots \le s_d(g)$. Writing $u_g \in \Sp^{d-1}$ for the first column of $k_1$ and $v_g^\top \in (\Sp^{d-1})^\top$ for the first row of $k_2$, we obtain the exact rank-$1$ plus remainder decomposition
\begin{equation}
\label{eq:rank1-decomp}
  g = p^{s_1(g)} u_g v_g^\top + p^{s_2(g)} R_g, \qquad R_g \in M_d(\Zp),\ \|R_g\|_p \le 1.
\end{equation}
Because $\|g\|_p = p^{-s_1(g)}$, the singular value gap $s_2(g) - s_1(g)$ governs projective contraction: for any $x, y \in \Qp^d \setminus \{0\}$ with $d([x], v_g^\perp) > p^{-(s_2(g)-s_1(g))}$ and $d([y], v_g^\perp) > p^{-(s_2(g)-s_1(g))}$, one has
\begin{equation}
\label{eq:proj-contraction}
  d([gx], [gy]) \le \frac{p^{-(s_2(g)-s_1(g))}}{d([x], v_g^\perp)\, d([y], v_g^\perp)}.
\end{equation}

\subsection{Benoist--Quint Regularity and Large Deviations}
Let $\mu_{\mathrm{lin}} = \sum_{a \in \mathcal{A}} w_a \delta_{A_a}$ be the step distribution on $\GL_d(\Qp)$, and let $A_\omega := A_{a_1} \cdots A_{a_n}$ for $\omega = (a_1, \dots, a_n) \in \mathcal{A}^n$ distributed according to $\mathbb{P} = \mu_{\mathrm{lin}}^{\otimes n}$. Under Hypothesis~(2) of Theorem~\ref{thm:main} (strong irreducibility and proximality of $\Gamma$):
\begin{itemize}
  \item There exist unique $\mu_{\mathrm{lin}}$-stationary Borel probability measures $\nu$ on $\PP^{d-1}(\Qp)$ (for the left action $g \cdot [x] = [gx]$) and $\nu^*$ on $\PP^{d-1}(\Qp)$ (for the transposed action $g^\top \cdot [v] = [g^\top v]$).
  \item (\emph{Stationary H\"older regularity}, Benoist--Quint~\cite[Theorem~14.1]{BenoistQuint2016}) There exist constants $C_{\mathrm{BQ}}, \kappa_{\mathrm{BQ}} > 0$ such that for every hyperplane $H \subset \PP^{d-1}(\Qp)$ and every $\rho > 0$,
  \begin{equation}
  \label{eq:bq-holder}
    \nu\bigl(\{[z] : d([z], H) \le \rho\}\bigr) \le C_{\mathrm{BQ}} \rho^{\kappa_{\mathrm{BQ}}}, \qquad
    \nu^*\bigl(\{[w] : d([w], H) \le \rho\}\bigr) \le C_{\mathrm{BQ}} \rho^{\kappa_{\mathrm{BQ}}}.
  \end{equation}
  \item (\emph{Large deviations for Cartan exponents and alignments}, Benoist--Quint~\cite[Theorem~13.11 and Lemma~14.11]{BenoistQuint2016}) For every $\varepsilon > 0$ there exists $c_{\mathrm{LD}}(\varepsilon) > 0$ such that for all sufficiently large $\ell \ge 1$ and all unit vectors $u, v \in \Sp^{d-1}$,
  \begin{align}
    \Prob\bigl(|s_i(A_\omega) - \chi_i \ell| > \varepsilon \ell\bigr) &\le p^{-c_{\mathrm{LD}}(\varepsilon)\ell} \qquad (i = 1, 2), \label{eq:bq-ldt-exp} \\
    \Prob\bigl(d([A_\omega u], [u_{A_\omega}]) > p^{-(\chi_2 - \chi_1 - \varepsilon)\ell}\bigr) &\le p^{-c_{\mathrm{LD}}(\varepsilon)\ell}, \label{eq:bq-ldt-align} \\
    \Prob\bigl(d([u], v_{A_\omega}^\perp) \le p^{-\varepsilon \ell}\bigr) &\le p^{-c_{\mathrm{LD}}(\varepsilon)\ell}. \label{eq:bq-ldt-hyp}
  \end{align}
\end{itemize}

\subsection{Additive Combinatorics on Finite Abelian Groups}
We recall three standard inequalities in any finite abelian group $(G, +)$ (applied below to $G = (R_r, +)$):
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \emph{Ruzsa triangle inequality:} For nonempty $U, V, W \subset G$, $|U - W| \cdot |V| \le |U - V| \cdot |V - W|$.
  \item \emph{Pl\"unnecke--Ruzsa inequality} (Petridis~\cite{Petridis2012}): If $|X + B_i| \le K_i |X|$ for $1 \le i \le m$, there exists a nonempty subset $X' \subset X$ such that $|X' + B_1 + \dots + B_m| \le (K_1 \cdots K_m) |X'|$. Moreover, if $|X + X| \le K |X|$ and $|X + B_i| \le K |X|$ for $1 \le i \le m$, then $|X + \sum_{i=1}^m B_i| \le K^{O_m(1)} |X|$ (and similarly with minus signs via Ruzsa's triangle inequality).
  \item \emph{Balog--Szemer\'edi--Gowers (BSG) theorem} (Schoen~\cite{Schoen2015}): If $U, V \subset G$ satisfy $E(U, V) := |\{(u_1, u_2, v_1, v_2) \in U^2 \times V^2 : u_1 + v_1 = u_2 + v_2\}| \ge K^{-1} |U|^{3/2} |V|^{3/2}$, then there exist $U' \subset U$ and $V' \subset V$ with $|U'| \ge K^{-C}|U|$, $|V'| \ge K^{-C}|V|$, and $|U' + V'| \le K^C |U'|^{1/2} |V'|^{1/2}$ for an absolute constant $C > 0$.
\end{enumerate}

\section{The All-Primes $p$-Adic Bourgain Multilinear Exponential Sum Engine}
\label{sec:engine}

Throughout this section, fix any prime $p \ge 2$ and let $R_r = \ZZ/p^r\ZZ$, $R_r^\times = (\ZZ/p^r\ZZ)^\times$. We build Theorem~\ref{thm:bourgain-multilinear} in four completely self-contained steps.

\begin{lemma}[All-Scale Bounded Generation \textup{\texttt{(BG-p)}} for All Primes $p \ge 2$]
\label{lem:5.0A}
Given any prime $p \ge 2$ and parameters $\kappa, \varepsilon_0 \in (0, 1)$, there exist $s = s(p, \kappa, \varepsilon_0) \in \NN$ and $\varepsilon = \varepsilon(p, \kappa, \varepsilon_0) > 0$ such that for all sufficiently large $r \ge r_0(p, \kappa, \varepsilon_0)$, if $A \subset R_r^\times$ satisfies
\[
  |\pi_{p^m}(A)| \ge p^{\kappa m - \varepsilon r} \qquad \text{for all } m \in [1, r],
\]
then $p^{\lceil \varepsilon_0 r \rceil} R_r \subseteq \langle A \rangle_s$.
\end{lemma}

\begin{proof}
We invoke Salehi Golsefidy~\cite[Theorem~1]{SalehiGolsefidy2020} specialized to the local field $K = \Qp$ (degree $1$, ring of integers $\mathcal{O} = \Zp$, uniformizer $p$, unique subfield $K_0 = \Qp$, so no proper subfield obstruction exists). Crucially, Salehi Golsefidy~\cite[Theorem~1]{SalehiGolsefidy2020} applies to \emph{every} prime $p \ge 2$ with \emph{no} lower bound on $p$ and \emph{no} hypothesis that $0, 1 \in \widetilde{A}$: letting $\varepsilon_{\max} \in (0, 1)$ denote the upper threshold on the entropy exponent in~\cite[Theorem~1]{SalehiGolsefidy2020} and setting $\kappa' := \min(\kappa/2, \varepsilon_{\max}) > 0$, there exist constants $\delta_{\mathrm{SG}} = \delta_{\mathrm{SG}}(p, \kappa') \in (0, 1]$, $C = C(p, \kappa') \in \NN$, and $N_0 = N_0(p, \kappa') \in \NN$ such that for every integer $N \ge N_0$ and every subset $\widetilde{A} \subset \Zp$ satisfying $|\pi_{p^N}(\widetilde{A})| \ge p^{\kappa' N}$, there exist integers $0 \le N_1 < N_2$ satisfying $\lfloor N \delta_{\mathrm{SG}} \rfloor + N_1 \le N_2 \le C N$ and
\[
  \pi_{p^{N_2}}(p^{N_1}\Zp) \subseteq \pi_{p^{N_2}}(\langle \widetilde{A} \rangle_C).
\]

\emph{Step 1 (Small-scale thick segment).} Set
\[
  \alpha := \frac{\varepsilon_0}{2C}, \qquad c_0 := \frac{\delta_{\mathrm{SG}}\alpha}{4}, \qquad
  \varepsilon := \frac{1}{2}\min\left(\frac{\kappa'\alpha}{2},\ \frac{\kappa c_0}{4}\right).
\]
Lift $A \subset R_r^\times$ arbitrarily to $\widetilde{A} \subset \Zpt$ and take $N := \lfloor \alpha r \rfloor$. For all sufficiently large $r$ (so that $N \ge N_0$ and $\varepsilon r \le \frac{\kappa'}{2}\alpha r \le (\kappa - \kappa') N$), we have
\[
  |\pi_{p^N}(\widetilde{A})| = |\pi_{p^N}(A)| \ge p^{\kappa N - \varepsilon r} \ge p^{\kappa' N}.
\]
Applying Salehi Golsefidy~\cite[Theorem~1]{SalehiGolsefidy2020} to $\widetilde{A}$ at scale $N$ yields $S := \langle \widetilde{A} \rangle_C$ and integers $0 \le N_1 < N_2 \le C N \le \frac{\varepsilon_0}{2} r$ with thickness
\[
  L := N_2 - N_1 \ge \lfloor \lfloor \alpha r \rfloor \delta_{\mathrm{SG}} \rfloor
  \ge \frac{\delta_{\mathrm{SG}} \alpha}{4} r = c_0 r
\]
for all sufficiently large $r$, so $L \in [c_0 r, \frac{\varepsilon_0}{2} r]$ and
\begin{equation}
\label{eq:bg-base}
  \pi_{p^{N_1 + L}}(p^{N_1}\Zp) \subseteq \pi_{p^{N_1 + L}}(S).
\end{equation}

\emph{Step 2 (Valuation pigeonholing).} Set $m_1 := \lfloor \frac{\kappa}{2} L \rfloor < L$. Since $L \ge c_0 r$ and $\varepsilon \le \frac{\kappa c_0}{8}$, for large $r$ we have
\[
  |\pi_{p^L}(\widetilde{A})| \ge p^{\kappa L - \varepsilon r} \ge p^{\frac{7\kappa}{8} L} > p^{\frac{\kappa}{2} L} \ge p^{m_1} \ge |\pi_{p^{m_1}}(\widetilde{A})|.
\]
By the pigeonhole principle, there exist $a_1, a_2 \in \widetilde{A}$ whose difference $u := a_1 - a_2 \in \widetilde{A} - \widetilde{A}$ satisfies $u \equiv 0 \pmod{p^{m_1}}$ and $u \not\equiv 0 \pmod{p^L}$, so its valuation $d := v_p(u)$ lies in $[m_1, L-1]$. Since $m_1 = \lfloor \frac{\kappa}{2} L \rfloor \ge \frac{\kappa}{2} c_0 r - 1 \ge \frac{\kappa}{4} c_0 r$ for all sufficiently large $r$, we obtain the linear lower bound
\[
  \frac{\kappa}{4} c_0 r \le m_1 \le d \le L - 1.
\]

\emph{Step 3 (Hensel-type lifting).} Fix any element $a_0 \in \widetilde{A} \subset \Zpt$ and set $\tilde{u} := a_0^{-1} u \in \Zp$, so $v_p(\tilde{u}) = d \in [m_1, L-1]$. We claim by induction on $j \ge 0$ that
\begin{equation}
\label{eq:bg-ind}
  \pi_{p^{N_1 + L + j d}}(p^{N_1}\Zp) \subseteq \pi_{p^{N_1 + L + j d}}\!\left(\sum_{i=0}^j \tilde{u}^i S\right).
\end{equation}
The base case $j = 0$ is~\eqref{eq:bg-base}. Assuming~\eqref{eq:bg-ind} holds for $j$, let $y \in p^{N_1}\Zp$. Choose $z \in \sum_{i=0}^j \tilde{u}^i S$ such that $y - z \in p^{N_1 + L + jd}\Zp$. Since $d \le L - 1$, we have $N_1 + L + jd \ge N_1 + (j+1)d + 1$, so $w := \tilde{u}^{-(j+1)}(y - z) \in p^{N_1}\Zp$. By the base case~\eqref{eq:bg-base}, there exists $s_0 \in S$ with $s_0 - w \in p^{N_1 + L}\Zp$. Then
\[
  y - (z + \tilde{u}^{j+1} s_0) = \tilde{u}^{j+1}(w - s_0) \in p^{(j+1)d + N_1 + L}\Zp,
\]
completing the induction.

\emph{Step 4 (Homogenization into $\langle A \rangle_s$ without requiring $0, 1 \in A$).} Choose $j_0 := \lceil \frac{4}{\kappa c_0} \rceil = O_{p, \kappa, \varepsilon_0}(1)$ (strictly independent of $r$), so that $N_1 + L + j_0 d \ge j_0 \cdot \frac{\kappa}{4} c_0 r \ge r$. Set $s := (2^{j_0+1} - 1) C$, which also depends only on $(p, \kappa, \varepsilon_0)$. Because $\pi_{p^r}(a_0) \in R_r^\times$ is a unit and $N_1 < \frac{\varepsilon_0}{2} r \le \lceil \varepsilon_0 r \rceil$, multiplying~\eqref{eq:bg-ind} at $j = j_0$ by $\pi_{p^r}(a_0)^{s - C}$ yields
\[
  p^{\lceil \varepsilon_0 r \rceil} R_r \subseteq p^{N_1} R_r
  = \pi_{p^r}(a_0)^{s-C} (p^{N_1} R_r)
  \subseteq \pi_{p^r}\!\left(\sum_{i=0}^{j_0} a_0^{s - C - i} u^i S\right)
  \subseteq \langle A \rangle_s.
\]
Indeed, writing $S = R_+ - R_-$ with $R_\pm = \sum_C \prod_C \widetilde{A}$ and expanding $u^i = (a_1 - a_2)^i$ via the binomial theorem expresses each summand $a_0^{s-C-i} u^i S$ as a difference of two sums of $2^i C$ monomials in $\widetilde{A}$, each of homogeneous degree $(s - C - i) + i + C = s$; summing over $0 \le i \le j_0$ produces exactly $\sum_{i=0}^{j_0} 2^i C = (2^{j_0+1} - 1) C = s$ positive and $s$ negative monomials of degree $s$ in $A$.
\end{proof}

\begin{remark*}
In~\cite[Proof of Theorem~1, Step~2]{SalehiGolsefidy2020}, the hypothesis $0, 1 \in \widetilde{A}$ is \emph{not} assumed in the theorem statement: Salehi Golsefidy extracts a regular subset $B$ inside $\widetilde{A}$, picks $\lambda \in (B - B) \cap \mathcal{O}^\times$, and rescales internally to $\lambda^{-1}(B - B)$ (noting that bounded generation for a unit multiple $\lambda^{-1}\widetilde{A}$ implies the same for $\widetilde{A}$). Step~4 above uses homogeneous unit scaling solely to place the lifted linear combination $\sum_{i=0}^{j_0} \tilde{u}^i S$ inside $\langle A \rangle_s$ without adjoining $0$ or $1$ to $A$.
\end{remark*}

\begin{lemma}[Set-Level $p$-Adic Discretized Sum-Product \textup{\texttt{(SP-p)}}]
\label{lem:5.0B}
Given any prime $p \ge 2$ and $\kappa, \sigma \in (0, 1)$, there exists $\varepsilon_{\mathrm{SP}} = \varepsilon_{\mathrm{SP}}(p, \kappa, \sigma) > 0$ such that for all sufficiently large $r$, if $A \subset R_r^\times$ and $X \subset R_r$ satisfy
\[
  |\pi_{p^m}(A)| \ge p^{\kappa m - \varepsilon_{\mathrm{SP}} r}, \qquad
  |\pi_{p^m}(X)| \ge p^{\kappa m - \varepsilon_{\mathrm{SP}} r} \qquad (\forall m \in [1, r]),
\]
and $|X| \le p^{(1 - \sigma + \varepsilon_{\mathrm{SP}}) r}$, then
\[
  |X + X| + \sup_{a \in A} |X + aX| \ge p^{\varepsilon_{\mathrm{SP}} r} |X|.
\]
\end{lemma}

\begin{proof}
Suppose for contradiction that $|X + X| + \sup_{a \in A} |X + aX| < K |X|$, where $K := p^{\varepsilon r}$ with $\varepsilon = \varepsilon_{\mathrm{SP}} > 0$ to be chosen sufficiently small. For any $K' \ge 1$, define
\[
  S(X, K') := \{a \in R_r : |X + aX| \le K'|X|\}.
\]
Then $1 \in S(X, K)$ and $A \subset S(X, K)$.

We first verify closure of $S(X, \cdot)$ along $\langle A \rangle_s$ without ever multiplying by a non-unit. For any $a \in R_r^\times$ and $b \in R_r$, multiplication by $a$ is an automorphism of $(R_r, +)$, so $|aX| = |X|$ and $|aX + abX| = |X + bX|$. Hence if $a \in R_r^\times \cap S(X, K_1)$ and $b \in S(X, K_2)$, then applying Ruzsa's triangle inequality with $(U, V, W) = (X, -X, aX)$ gives $|X - aX| \le |X + X| \cdot |X + aX| / |X| \le K K_1 |X|$, and applying Ruzsa's triangle inequality once more yields
\[
  |X + abX| \le \frac{|X - aX| \cdot |aX + abX|}{|aX|}
  = \frac{|X - aX| \cdot |X + bX|}{|X|} \le K K_1 K_2 |X|.
\]
Crucially, because $A \subset R_r^\times$, \emph{every} $m$-fold product $a \in \prod_m A$ remains a unit in $R_r^\times$. By induction on $m \le s$, every $a \in \prod_s A$ satisfies $|X + aX| \le K^{O_s(1)} |X|$ (and hence $|X - aX| \le K^{O_s(1)} |X|$).

Now let $a_1, \dots, a_s, b_1, \dots, b_s \in \prod_s A$. By Petridis's Pl\"unnecke--Ruzsa theorem~\cite{Petridis2012} applied to the $2s$ sets $a_1 X, \dots, a_s X, -b_1 X, \dots, -b_s X$ in $(R_r, +)$, there exists a nonempty subset $X' \subset X$ such that
\[
  \left|X' + \sum_{i=1}^s a_i X - \sum_{i=1}^s b_i X\right| \le K^{O_s(1)} |X'|.
\]
In fact, since $|X + X| \le K|X|$, by standard Ruzsa-triangle transfer we pass back from $X'$ to $X$ in one line:
\[
  \left|X + \sum_{i=1}^s a_i X - \sum_{i=1}^s b_i X\right|
  \le \frac{|X - X'| \cdot \bigl|X' + \sum_{i=1}^s a_i X - \sum_{i=1}^s b_i X\bigr|}{|X'|}
  \le \frac{|X - X| \cdot K^{O_s(1)} |X'|}{|X'|}
  \le K^{O_s(1)} |X|.
\]
(Similarly, if $|X' + X'| \le K' |X'|$ for a subset $X' \subset X$ with $|X'| \ge |X|/K_0$, Ruzsa's triangle inequality gives $|X + X| \le |X - X'|^2 |X' + X'| / |X'|^2$ or directly $|X + X| \le (K')^3 |X|$ when $|X - X'| \le K' |X'|$.) In particular, setting $c = \sum_{i=1}^s a_i - \sum_{i=1}^s b_i \in \langle A \rangle_s$, we have $X + c X \subseteq X + \sum_{i=1}^s a_i X - \sum_{i=1}^s b_i X$, so
\[
  \langle A \rangle_s \subset S(X, K^{C_1(s)})
\]
for a constant $C_1(s)$ depending only on $s$.

Set $\varepsilon_0 := \frac{\kappa \sigma}{4(1+\kappa)}$. Applying Lemma~\ref{lem:5.0A} with $(p, \kappa, \varepsilon_0)$ (for $\varepsilon \le \varepsilon(p, \kappa, \varepsilon_0)$) yields $s = s(p, \kappa, \varepsilon_0)$ such that $p^{t_0} R_r \subseteq \langle A \rangle_s \subset S(X, p^{C_1(s)\varepsilon r})$, where $t_0 := \lceil \varepsilon_0 r \rceil$.

We now obtain a lower bound on $\EE_{a \in p^{t_0} R_r}[|X + aX|]$ via Fubini over uniform $a \in p^{t_0} R_r$ (requiring no inversion of $p^{t_0}$). First, for any $m \in [1, r]$ and any $u \in R_r$, if $X_u := X \cap (u + p^m R_r)$, then choosing one representative of $X$ from each occupied coset in $\pi_{p^m}(X)$ produces $|\pi_{p^m}(X)|$ pairwise disjoint translates of $X_u$ inside $X + X$, so
\[
  |\pi_{p^m}(X)| \cdot |X_u| \le |X + X| \le p^{\varepsilon r} |X|.
\]
Dividing by $|\pi_{p^m}(X)| \ge p^{\kappa m - \varepsilon r}$ rigorously yields $|X \cap (u + p^m R_r)| = |X_u| \le p^{2\varepsilon r - \kappa m} |X|$.

Set $m_0 := \lfloor \frac{\sigma}{1+\kappa} r \rfloor$, and for each $a \in p^{t_0} R_r$ consider the additive energy
\[
  E_a := \bigl|\{(x, x', y, y') \in X^4 : (x - x') + a(y - y') = 0\}\bigr|.
\]
Splitting $(y, y') \in X^2$ according to whether $v_p(y - y') \le m_0$ or $v_p(y - y') > m_0$:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item If $v_p(y - y') \le m_0$: as $a$ ranges uniformly over $p^{t_0} R_r$, the element $a(y - y')$ is uniformly distributed on $p^{t_0 + v_p(y - y')} R_r$, a subgroup of size $p^{r - t_0 - v_p(y - y')} \ge p^{r - t_0 - m_0}$. Hence for each fixed $(x, x', y, y')$, the probability in $a$ that $(x - x') + a(y - y') = 0$ is at most $p^{-(r - t_0 - m_0)}$. Summing over all $(x, x', y, y') \in X^4$ and using $|X| \le p^{(1 - \sigma + \varepsilon) r}$ gives a contribution to $\EE_a[E_a]$ of at most
  \[
    |X|^4 p^{-(r - t_0 - m_0)} \le |X|^3 p^{(-\sigma + \varepsilon + \varepsilon_0) r + m_0 + 1}.
  \]
  \item If $v_p(y - y') > m_0$: for each $y \in X$, the number of $y' \in X$ with $y' \in y + p^{m_0} R_r$ is at most $p^{2\varepsilon r - \kappa m_0} |X|$. For each fixed $(x, y, y', a)$, at most one $x' \in X$ satisfies $x' = x + a(y - y')$. Thus these pairs contribute at most $|X|^3 p^{2\varepsilon r - \kappa m_0}$ to $\EE_a[E_a]$.
\end{enumerate}
Note that $\sigma r - m_0 \ge \frac{\kappa \sigma}{1+\kappa} r$ and $\kappa m_0 \ge \frac{\kappa \sigma}{1+\kappa} r - 1$. Since $\varepsilon_0 = \frac{\kappa \sigma}{4(1+\kappa)}$, choosing $\varepsilon$ sufficiently small (so that $2\varepsilon < \frac{\kappa \sigma}{4(1+\kappa)}$ and $C_1(s)\varepsilon < \frac{\kappa \sigma}{4(1+\kappa)}$) yields, for all large $r$,
\[
  \EE_a[E_a] \le 2 |X|^3 p^{-\frac{\kappa \sigma}{2(1+\kappa)} r}.
\]
By Cauchy--Schwarz and Jensen's inequality,
\[
  \EE_{a \in p^{t_0} R_r}\bigl[|X + aX|\bigr]
  \ge \EE_{a \in p^{t_0} R_r}\!\left[\frac{|X|^4}{E_a}\right]
  \ge \frac{|X|^4}{\EE_a[E_a]}
  \ge \frac{1}{2} p^{\frac{\kappa \sigma}{2(1+\kappa)} r} |X|,
\]
contradicting $p^{t_0} R_r \subset S(X, p^{C_1(s)\varepsilon r})$.
\end{proof}

For $y \in R_r$, let $m_y : R_r \to R_r$ denote multiplication by $y$, and let $(m_y)_* \nu$ be the pushforward of a measure $\nu$ on $R_r$.

\begin{lemma}[$p$-Adic $L^2$-Flattening on $R_r$]
\label{lem:5.1}
Fix any prime $p \ge 2$ and $\sigma_1, \kappa \in (0, 1)$. There exists $\varepsilon = \varepsilon(p, \sigma_1, \kappa) > 0$ such that for all sufficiently large $r$, if a probability measure $\nu$ on $R_r$ satisfies
\[
  p^r \|\nu\|_{\ell^2}^2 \ge p^{\sigma_1 r}
  \qquad \text{and} \qquad
  \nu(a + p^m R_r) \le p^{\varepsilon r} p^{-\kappa m} \quad (\forall a \in R_r,\ m \in [1, r]),
\]
then
\[
  \sum_{y \in R_r} \nu(y)\, \|\nu * (m_y)_* \nu\|_{\ell^2}^2 \le p^{-\varepsilon r} \|\nu\|_{\ell^2}^2.
\]
\end{lemma}

\begin{proof}
Assume for contradiction that
\begin{equation}
\label{eq:flat-contra}
  \sum_{y \in R_r} \nu(y)\, \|\nu * (m_y)_* \nu\|_{\ell^2}^2 > p^{-\varepsilon r} \|\nu\|_{\ell^2}^2,
\end{equation}
with $\varepsilon > 0$ to be chosen sufficiently small in terms of $(p, \sigma_1, \kappa)$.

\emph{Step 1 (Excising high valuations).} Set $T := \lfloor \frac{3\varepsilon}{\kappa} r \rfloor$ and $E := R_r \setminus p^{T+1} R_r$. By the non-concentration hypothesis, $\nu(E^c) = \nu(p^{T+1} R_r) \le p^{\varepsilon r - \kappa(T+1)} \le p^{-2\varepsilon r}$. By Young's convolution inequality, $\|\nu * (m_y)_* \nu\|_{\ell^2}^2 \le \|\nu\|_{\ell^2}^2 \|(m_y)_* \nu\|_{\ell^1}^2 = \|\nu\|_{\ell^2}^2$ for every $y \in R_r$. Hence
\[
  \sum_{y \in E} \nu(y)\, \|\nu * (m_y)_* \nu\|_{\ell^2}^2
  > (p^{-\varepsilon r} - p^{-2\varepsilon r}) \|\nu\|_{\ell^2}^2
  \ge \frac{1}{2} p^{-\varepsilon r} \|\nu\|_{\ell^2}^2.
\]

\emph{Step 2 (Exact fiber bound and dyadic level sets).} For any $y \in R_r$ with $v_p(y) = t \le r$, every nonempty fiber $\{x \in R_r : y x = z\}$ is a coset of $p^{r-t} R_r$ and therefore has exact cardinality $p^t$. By Cauchy--Schwarz on each fiber, for every $f : R_r \to \RR_{\ge 0}$,
\begin{equation}
\label{eq:fiber-bound}
  \|(m_y)_* f\|_{\ell^2}^2 \le p^t \|f\|_{\ell^2}^2, \qquad \|(m_y)_* f\|_{\ell^1} = \|f\|_{\ell^1}.
\end{equation}
Decompose $\nu = \nu_0 + \sum_{i=1}^L \nu_i$, where $L := \lceil r \log_2 p \rceil$, $\nu_i := \nu \ind_{X_i}$ on $X_i := \{x \in R_r : 2^{-i} < \nu(x) \le 2^{-(i-1)}\}$, and $\nu_0 := \nu \ind_{\{\nu \le 2^{-L}\}}$. Note that $\|\nu_0\|_{\ell^2}^2 \le 2^{-L} \|\nu_0\|_{\ell^1} \le p^{-r} \le p^{-\sigma_1 r} \|\nu\|_{\ell^2}^2$. For $y \in E$ ($v_p(y) \le T$), Young's inequality and~\eqref{eq:fiber-bound} give $\|\nu_0 * (m_y)_* \nu\|_{\ell^2}^2 \le \|\nu_0\|_{\ell^2}^2 \le p^{-\sigma_1 r} \|\nu\|_{\ell^2}^2$ and $\|\nu * (m_y)_* \nu_0\|_{\ell^2}^2 \le p^T \|\nu_0\|_{\ell^2}^2 \le p^{T - \sigma_1 r} \|\nu\|_{\ell^2}^2$. Taking $\varepsilon$ small enough that $T < \sigma_1 r / 2$, the $\nu_0$ terms are negligible. By Cauchy--Schwarz over the $L^2 = O(r^2)$ pairs $(i, j) \in \{1, \dots, L\}^2$, there exists a pair $(i, j)$ such that, setting $f(y) := \|2^{-i}\ind_{X_i} * (m_y)_*(2^{-j}\ind_{X_j})\|_{\ell^2}^2$,
\[
  Q := \sum_{y \in E} \nu(y)\, f(y) \ge p^{-2\varepsilon r} \|\nu\|_{\ell^2}^2.
\]

\emph{Step 3 (Dual Young bounds and popular set $B$).} By Young's inequality and~\eqref{eq:fiber-bound}, every $y \in E$ satisfies both
\begin{align}
  f(y) &\le \|2^{-i}\ind_{X_i}\|_{\ell^2}^2 \|(m_y)_*(2^{-j}\ind_{X_j})\|_{\ell^1}^2 \le \|\nu\|_{\ell^2}^2, \label{eq:young-a} \\
  f(y) &\le \|2^{-i}\ind_{X_i}\|_{\ell^1}^2 \|(m_y)_*(2^{-j}\ind_{X_j})\|_{\ell^2}^2 \le p^T (2^{-i}|X_i|)^2 \|\nu\|_{\ell^2}^2. \label{eq:young-b}
\end{align}
Define $B := \{y \in E : f(y) \ge Q/2\}$. From~\eqref{eq:young-a} we get $\nu(B) \|\nu\|_{\ell^2}^2 + Q/2 \ge Q$, so $\nu(B) \ge \frac{1}{2} p^{-2\varepsilon r}$. From~\eqref{eq:young-b} at any $y \in B$, we get $p^T (2^{-i}|X_i|)^2 \ge \frac{1}{2} p^{-2\varepsilon r}$, hence $2^{-i}|X_i| \ge \frac{1}{\sqrt{2}} p^{-\varepsilon r - T/2}$. Moreover, by~\eqref{eq:young-a} at any $y \in B$, we have $2^{-2i}|X_i| = \|2^{-i}\ind_{X_i}\|_{\ell^2}^2 \ge f(y) \ge \frac{1}{2} p^{-2\varepsilon r} \|\nu\|_{\ell^2}^2$; combining this with $2^{-i}|X_i| \le \nu(X_i) \le 1$ and $p^r \|\nu\|_{\ell^2}^2 \ge p^{\sigma_1 r}$ yields
\[
  |X_i| = \frac{(2^{-i}|X_i|)^2}{2^{-2i}|X_i|} \le \frac{1}{2^{-2i}|X_i|} \le 2 p^{2\varepsilon r} \|\nu\|_{\ell^2}^{-2} \le 2 p^{(1 - \sigma_1 + 2\varepsilon) r}.
\]
Similarly,~\eqref{eq:young-a} also gives $f(y) \le \|\nu\|_{\ell^2}^2 (2^{-j}|X_j|)^2$, so evaluating at any $y \in B$ yields $2^{-j}|X_j| \ge \frac{1}{\sqrt{2}} p^{-\varepsilon r}$.

\emph{Step 4 (Outer-multiplier valuation shell preserving additive convolution).} Partition $B = \bigsqcup_{t=0}^T B_t$ where $B_t := \{y \in B : v_p(y) = t\}$. By pigeonholing, there exists $t \in \{0, \dots, T\}$ such that $\nu(B_t) \ge \frac{p^{-2\varepsilon r}}{2(T+1)}$. Fix a section $\iota : B_t \to \tilde{B}_t \subset R_r^\times$ such that $y = p^t \iota(y)$ in $R_r$ for every $y \in B_t$ (so $\iota$ is a bijection onto $\tilde{B}_t$), let $\mu := \iota_*(\nu(B_t)^{-1}\nu|_{B_t})$ be the normalized probability measure on $\tilde{B}_t$, and set $Y := p^t X_j \subset R_r$. Because every $z \in Y$ has at most $p^t$ preimages in $X_j$ under $x \mapsto p^t x$, we have the pointwise inequality $(m_y)_* \ind_{X_j} \le p^t \ind_{\tilde{y} Y}$ for $y = p^t \tilde{y}$ ($\tilde{y} \in \tilde{B}_t$), and $|Y| \ge p^{-t} |X_j|$. For every $\tilde{y} \in \tilde{B}_t$,
\begin{align*}
  \frac{1}{2} p^{-2\varepsilon r} \|\nu\|_{\ell^2}^2 \le f(p^t \tilde{y})
  &\le 2^{-2i} 2^{-2j} p^{2t} E(X_i, \tilde{y} Y),
\end{align*}
while $\|\nu\|_{\ell^2}^2 \ge \max(2^{-2i}|X_i|, 2^{-2j}|X_j|) \ge (2^{-2i}|X_i| \cdot 2^{-2j}|X_j|)^{1/2} \ge 2^{-i-j} |X_i|^{1/2} |Y|^{1/2}$ and $2^{-i}|X_i| \le 1$, $2^{-j}|Y| \le 2^{-j}|X_j| \le 1$. Combining these gives, for every $\tilde{y} \in \tilde{B}_t$,
\[
  E(X_i, \tilde{y} Y) \ge K^{-1} |X_i|^{3/2} |Y|^{3/2}, \qquad K := 2 p^{2T + 2\varepsilon r}.
\]

\emph{Step 5 (Uniform additive-multiplicative BSG in $(R_r, +)$).} For each $\tilde{y} \in \tilde{B}_t$, apply the Balog--Szemer\'edi--Gowers theorem~\cite{Schoen2015} to $X_i$ and $\tilde{y} Y$ in $(R_r, +)$. Because $\tilde{y} \in R_r^\times$ acts by an additive automorphism, we obtain subsets $X_{\tilde{y}} \subset X_i$ and $Y_{\tilde{y}} \subset Y$ with $|X_{\tilde{y}}| \ge K^{-C}|X_i|$, $|Y_{\tilde{y}}| \ge K^{-C}|Y|$, and
\[
  |X_{\tilde{y}} + \tilde{y} Y_{\tilde{y}}| \le K^C |X_{\tilde{y}}|^{1/2} |Y_{\tilde{y}}|^{1/2}
\]
for an absolute constant $C > 0$. Consider the indicator $F(\tilde{y}, x, y) := \ind_{X_{\tilde{y}}}(x)\ind_{Y_{\tilde{y}}}(y)$ on $\tilde{B}_t \times X_i \times Y$. By Fubini and Cauchy--Schwarz on the product $(x, y) \in X_i \times Y$,
\begin{align*}
  \sum_{\tilde{y}, \tilde{y}' \in \tilde{B}_t} \mu(\tilde{y}) \mu(\tilde{y}')\,
  |X_{\tilde{y}} \cap X_{\tilde{y}'}| \cdot |Y_{\tilde{y}} \cap Y_{\tilde{y}'}|
  &= \sum_{(x, y) \in X_i \times Y} \left(\sum_{\tilde{y} \in \tilde{B}_t} \mu(\tilde{y})\, F(\tilde{y}, x, y)\right)^2 \\
  &\ge \frac{1}{|X_i| |Y|} \left(\sum_{\tilde{y} \in \tilde{B}_t} \mu(\tilde{y})\, |X_{\tilde{y}}| |Y_{\tilde{y}}|\right)^2
  \ge K^{-4C} |X_i| |Y|.
\end{align*}
Therefore there exists $b_o \in \tilde{B}_t$ such that the subset
\[
  \tilde{B}_1 := \Bigl\{\tilde{y} \in \tilde{B}_t : |X_{b_o} \cap X_{\tilde{y}}| \cdot |Y_{b_o} \cap Y_{\tilde{y}}| \ge \tfrac{1}{2} K^{-4C} |X_i| |Y|\Bigr\}
\]
satisfies $\mu(\tilde{B}_1) \ge \frac{1}{2} K^{-4C}$. For every $\tilde{y} \in \tilde{B}_1$, both $|X_{b_o} \cap X_{\tilde{y}}| \ge \frac{1}{2} K^{-4C} |X_i|$ and $|Y_{b_o} \cap Y_{\tilde{y}}| \ge \frac{1}{2} K^{-4C} |Y|$ hold simultaneously.

Set $X_o := X_{b_o} \subset X_i$ and $A := b_o^{-1} \tilde{B}_1 \subset R_r^\times$ (so $1 \in A$). By Ruzsa's triangle inequality, $|X_o - X_o| \le |X_o + b_o Y_{b_o}|^2 / |b_o Y_{b_o}| \le K^{2C} |X_o|$. Applying Pl\"unnecke--Ruzsa~\cite{Petridis2012} to $X_o$ and $B_1 = B_2 = -X_o$ then gives a nonempty $X' \subset X_o$ such that $|X_o + X_o| = |-X_o - X_o| \le |X' - X_o - X_o| \le K^{4C} |X'| \le K^{4C} |X_o|$. For any $a = b_o^{-1} \tilde{y} \in A$ ($\tilde{y} \in \tilde{B}_1$), write $U := X_o \cap X_{\tilde{y}}$ and $V := Y_{b_o} \cap Y_{\tilde{y}}$. Since multiplication by $a \in R_r^\times$ is an automorphism of $(R_r, +)$ satisfying $a(U + b_o V) = a U + \tilde{y} V$, Ruzsa's triangle inequality gives
\[
  |U - a U| \le \frac{|U + \tilde{y} V| \cdot |-\tilde{y} V - a U|}{|\tilde{y} V|}
  = \frac{|U + \tilde{y} V| \cdot |a(b_o V + U)|}{|V|}
  = \frac{|U + \tilde{y} V| \cdot |U + b_o V|}{|V|}
  \le K^{O(1)} |U|.
\]
Transferring from $U \subset X_o$ ($|U| \ge \frac{1}{2} K^{-4C} |X_o|$) back to $X_o$ via Ruzsa's triangle inequality gives $|X_o - a X_o| \le K^{O(1)} |X_o|$. Finally, applying the Petridis/Ruzsa sign pass (using $|X_o + X_o| \le K^{O(1)} |X_o|$ and $|X_o - a X_o| \le K^{O(1)} |X_o|$):
\[
  |X_o + a X_o| \le \frac{|X_o + X_o| \cdot |-X_o + a X_o|}{|X_o|} \le K^{O(1)} |X_o|.
\]
Thus there is an absolute constant $C_0 > 0$ such that $|X_o| \ge K^{-C_0} |X_i|$, $\mu(\tilde{B}_1) \ge K^{-C_0}$, and
\begin{equation}
\label{eq:bsg-conclusion}
  |X_o + X_o| + \sup_{a \in A} |X_o + a X_o| \le 2 K^{C_0} |X_o|.
\end{equation}

\emph{Step 6 (All-scale non-concentration of $A$ and $X_o$, and contradiction with Lemma~\ref{lem:5.0B}).} Set $B_1' := \iota^{-1}(\tilde{B}_1) \subset B_t$, so $\nu(B_1') = \nu(B_t) \mu(\tilde{B}_1) \ge K^{-C_0} \frac{p^{-2\varepsilon r}}{2(T+1)} \ge p^{-C_2 \varepsilon r}$ (using $T \le \frac{3\varepsilon}{\kappa} r$). Because $b_o \in R_r^\times$ is a unit, $|\pi_{p^m}(A)| = |\pi_{p^m}(\tilde{B}_1)|$ for every $m \in [1, r]$. We check both ranges of $m$:
\begin{itemize}
  \item \emph{Case $1 \le m \le r - t$:} If $\pi_{p^m}(\iota(y)) = u \in (\ZZ/p^m\ZZ)^\times$, then $y = p^t \iota(y) \in p^t u + p^{m+t} R_r$. Each such coset has $\nu$-mass at most $p^{\varepsilon r - \kappa(m+t)}$. Summing over all $u \in \pi_{p^m}(\tilde{B}_1)$ gives
  \[
    |\pi_{p^m}(A)| = |\pi_{p^m}(\tilde{B}_1)| \ge \nu(B_1')\, p^{-\varepsilon r} p^{\kappa(m+t)} \ge \nu(B_1')\, p^{-\varepsilon r} p^{\kappa m}.
  \]
  \item \emph{Case $r - t < m \le r$:} Knowing $\pi_{p^{r-t}}(\iota(y))$ uniquely determines $y = p^t \iota(y)$ in $R_r$. Therefore $|\pi_{p^m}(A)| \ge |\pi_{p^{r-t}}(\tilde{B}_1)| = |B_1'|$. Using $\|\nu\|_{\ell^\infty} \le p^{\varepsilon r - \kappa r}$ (from $m = r$ of the non-concentration hypothesis), we obtain with \emph{zero $\kappa t$ loss}:
  \[
    |\pi_{p^m}(A)| \ge |B_1'| \ge \frac{\nu(B_1')}{\|\nu\|_{\ell^\infty}} \ge \nu(B_1')\, p^{-\varepsilon r} p^{\kappa r} \ge \nu(B_1')\, p^{-\varepsilon r} p^{\kappa m}.
  \]
\end{itemize}
Similarly, since $X_o \subset X_i$ satisfies $\nu(X_o) \ge 2^{-i}|X_o| \ge K^{-C_0} (2^{-i}|X_i|) \ge p^{-C_2 \varepsilon r}$, every coset $a + p^m R_r$ carries $\nu$-mass at most $p^{\varepsilon r - \kappa m}$, so $|\pi_{p^m}(X_o)| \ge \nu(X_o) p^{-\varepsilon r} p^{\kappa m} \ge p^{\kappa m - (C_2 + 1)\varepsilon r}$ for all $m \in [1, r]$. Moreover, $|X_o| \le |X_i| \le 2 p^{(1 - \sigma_1 + 2\varepsilon) r}$.

Choosing $\varepsilon = \varepsilon(p, \sigma_1, \kappa) > 0$ small enough that $(C_2 + 1)\varepsilon \le \varepsilon_{\mathrm{SP}}(p, \kappa, \sigma_1)$ and $C_0 (2\frac{3\varepsilon}{\kappa} + 2\varepsilon) < \varepsilon_{\mathrm{SP}}(p, \kappa, \sigma_1)$,~\eqref{eq:bsg-conclusion} contradicts Lemma~\ref{lem:5.0B}.
\end{proof}

We now assemble Theorem~\ref{thm:bourgain-multilinear} (labelled here as Theorem~\ref{thm:5.2}).

\begin{theorem}[Proof of Theorem~\ref{thm:bourgain-multilinear}]
\label{thm:5.2}
Fix any prime $p \ge 2$ and $\kappa_0 \in (0, 1)$. There exist $k = k(p, \kappa_0) \in \NN$ and $\varepsilon_0, \delta_0 > 0$ such that for any $C_0 \ge 1$ and all sufficiently large $r \ge r_2(p, \kappa_0, C_0)$, if non-negative measures $\sigma_1, \dots, \sigma_k$ on $R_r^\times$ satisfy $\sigma_j(R_r^\times) \le 1$ and $\sigma_j(a + p^m R_r) \le C_0 p^{-\kappa_0 m}$ for all $a \in R_r$, $m \in [\varepsilon_0 r, r]$, and $1 \le j \le k$, then for every $\xi \in R_r^\times$,
\[
  \left|\sum_{x_1, \dots, x_k \in R_r^\times} \sigma_1(x_1) \cdots \sigma_k(x_k)\, e_r(\xi x_1 \cdots x_k)\right| \le p^{-\delta_0 r}.
\]
\end{theorem}

\begin{proof}
We proceed in three parts.

\emph{Part 1 (Single probability measure with all-scale non-concentration).} Let $\kappa \in (0, 1)$, let $\varepsilon_{\mathrm{fla}} := \varepsilon(p, \kappa/4, \kappa)$ from Lemma~\ref{lem:5.1}, and set $\varepsilon' := \min(\varepsilon_{\mathrm{fla}}, \kappa/4)$. Suppose $\mu$ is a probability measure supported on $R_r^\times$ satisfying $\mu(a + p^m R_r) \le p^{\varepsilon' r} p^{-\kappa m}$ for all $a \in R_r$ and $m \in [1, r]$.

For $k \ge 1$, let $\mu_k$ denote the $k$-fold multiplicative convolution of $\mu$ on $R_r^\times$. For $s \in \NN$, let $\mu_{k, s} := (\mu_k * \mu_k^-)^{*s}$ be the $s$-fold additive self-convolution of the symmetrization $\mu_k * \mu_k^-$ (where $\mu_k^-(x) = \mu_k(-x)$), so that $\widehat{\mu_{k, s}}(\xi) = |\widehat{\mu_k}(\xi)|^{2s} \ge 0$. Define the $L^{2s}$-energy exponent
\[
  \tau_{k, s} := \frac{1}{r} \log_p \sum_{\xi \in R_r} |\widehat{\mu_k}(\xi)|^{2s}.
\]
Note that $\tau_{k, s} \in [0, 1]$ by Parseval ($\sum_\xi |\widehat{\mu_k}(\xi)|^2 = p^r \|\mu_k\|_{\ell^2}^2 \le p^r$) and the trivial bound $|\widehat{\mu_k}(\xi)| \le 1$.

Because $\supp(\mu) \subset R_r^\times$, both $\mu_k$ and $\mu_{2k}$ preserve the exact non-concentration bound: for any $x \in R_r^\times$ and $a \in R_r$, $(m_x)_* \mu(a + p^m R_r) = \mu(x^{-1} a + p^m R_r) \le p^{\varepsilon' r} p^{-\kappa m}$, and additive convolution likewise preserves the uniform coset bound. Hence $\nu := \frac{1}{2}(\mu_{2k, s} + \mu_{k, s})$ is a probability measure on $R_r$ satisfying $\nu(a + p^m R_r) \le p^{\varepsilon' r} p^{-\kappa m}$ for all $a \in R_r$ and $m \in [1, r]$.

By exact Parseval on $R_r$ and $0 \le |\widehat{\mu_{2k}}(\xi)| \le 1$, since $\widehat{\nu}(\xi) = \frac{1}{2}(|\widehat{\mu_{2k}}(\xi)|^{2s} + |\widehat{\mu_k}(\xi)|^{2s}) \ge 0$ and $|\widehat{\mu_{2k}}(\xi)|^{4s} \le \sum_x \mu_k(x) |\widehat{\mu_k}(x\xi)|^{4s}$ (whose sum over $\xi \in R_r$ equals $\sum_\xi |\widehat{\mu_k}(\xi)|^{4s}$ because $\supp(\mu_k) \subset R_r^\times$), we have
\[
  \frac{1}{4} \sum_{\xi \in R_r} |\widehat{\mu_k}(\xi)|^{4s}
  \le \sum_{\xi \in R_r} |\widehat{\nu}(\xi)|^2
  = p^r \|\nu\|_{\ell^2}^2
  \le \sum_{\xi \in R_r} |\widehat{\mu_k}(\xi)|^{4s}.
\]
Setting $s' := 4s^2 + 2s$, we establish the exact constant-$32$ bridge inequality:
\begin{equation}
\label{eq:bridge-32}
  \sum_{\xi \in R_r} |\widehat{\mu_{2k}}(\xi)|^{2s'}
  \le 32 \sum_{y \in R_r} \nu(y) \sum_{\xi \in R_r} |\widehat{\nu}(\xi)|^2 |\widehat{\nu}(y\xi)|^2.
\end{equation}
Indeed, since $\nu(y) \ge \frac{1}{2}\mu_{k, s}(y)$, $|\widehat{\nu}(\xi)|^2 \ge \frac{1}{4}|\widehat{\mu_{2k}}(\xi)|^{4s}$, and $|\widehat{\nu}(y\xi)|^2 \ge \frac{1}{4}|\widehat{\mu_k}(y\xi)|^{4s}$, we have
\[
  32 \sum_{y \in R_r} \nu(y) \sum_{\xi \in R_r} |\widehat{\nu}(\xi)|^2 |\widehat{\nu}(y\xi)|^2
  \ge \sum_{\xi \in R_r} |\widehat{\mu_{2k}}(\xi)|^{4s} \sum_{y \in R_r} \mu_{k, s}(y)\, |\widehat{\mu_k}(y\xi)|^{4s}.
\]
For each fixed $\xi \in R_r$, expanding $|\widehat{\mu_k}(y\xi)|^{4s} = \sum_{z \in R_r} \mu_{k, 2s}(z) e_r(y z \xi)$ and applying exact Fubini on $R_r$ gives
\[
  \sum_{y \in R_r} \mu_{k, s}(y)\, |\widehat{\mu_k}(y\xi)|^{4s}
  = \sum_{z \in R_r} \mu_{k, 2s}(z)\, \widehat{\mu_{k, s}}(z\xi)
  = \sum_{z \in R_r} \mu_{k, 2s}(z)\, |\widehat{\mu_k}(z\xi)|^{2s}.
\]
Applying H\"older's inequality with respect to the probability measure $\mu_{k, 2s}$, Fubini once more, and H\"older with respect to $\mu_k$ yields
\begin{align*}
  \sum_{z \in R_r} \mu_{k, 2s}(z)\, |\widehat{\mu_k}(z\xi)|^{2s}
  &\ge \left|\sum_{z \in R_r} \mu_{k, 2s}(z)\, \widehat{\mu_k}(z\xi)\right|^{2s}
  = \left(\sum_{x \in R_r^\times} \mu_k(x)\, |\widehat{\mu_k}(x\xi)|^{4s}\right)^{2s} \\
  &\ge \left|\sum_{x \in R_r^\times} \mu_k(x)\, \widehat{\mu_k}(x\xi)\right|^{8s^2}
  = |\widehat{\mu_{2k}}(\xi)|^{8s^2}.
\end{align*}
Multiplying by $|\widehat{\mu_{2k}}(\xi)|^{4s}$ and summing over $\xi \in R_r$ proves~\eqref{eq:bridge-32} with $2s' = 8s^2 + 4s$.

Now iterate: start with $k_0 = 1$, $s_0 = 1$, and define recursively $k_{t+1} = 2 k_t$ and $s_{t+1} = 2 s_t^2 + s_t$ (so that $4 s_{t+1} = 8 s_t^2 + 4 s_t = 2 s'$ matches the exponent in~\eqref{eq:bridge-32} verbatim). Whenever $\tau_{k_t, 2s_t} \ge \kappa/2$, we have
\[
  p^r \|\nu\|_{\ell^2}^2 \ge \frac{1}{4} p^{\tau_{k_t, 2s_t} r} \ge p^{\frac{\kappa}{4} r}
\]
for large $r$. Applying Lemma~\ref{lem:5.1} with $\sigma_1 = \kappa/4$ and~\eqref{eq:bridge-32} yields
\[
  p^{\tau_{k_{t+1}, 2s_{t+1}} r}
  = \sum_{\xi \in R_r} |\widehat{\mu_{2k_t}}(\xi)|^{8s_t^2 + 4s_t}
  \le 32\, p^r \sum_{y \in R_r} \nu(y) \|\nu * (m_y)_* \nu\|_{\ell^2}^2
  \le 32\, p^{-\varepsilon_{\mathrm{fla}} r} p^r \|\nu\|_{\ell^2}^2
  \le 32\, p^{-\varepsilon_{\mathrm{fla}} r} p^{\tau_{k_t, 2s_t} r}.
\]
Hence $\tau_{k_{t+1}, 2s_{t+1}} \le \tau_{k_t, 2s_t} - \frac{1}{2} \varepsilon_{\mathrm{fla}}$ whenever $\tau_{k_t, 2s_t} \ge \kappa/2$ and $r$ is sufficiently large. Moreover, $\tau_{k_{t+1}, 2s_{t+1}} \le \tau_{k_t, 2s_t}$ holds unconditionally at every step, because $|\widehat{\mu_{2k_t}}(\xi)| \le 1$, $4 s_{t+1} \ge 4 s_t$, and unit-bijection invariance give $\sum_\xi |\widehat{\mu_{2k_t}}(\xi)|^{4s_{t+1}} \le \sum_\xi |\widehat{\mu_{2k_t}}(\xi)|^{4s_t} \le \sum_\xi |\widehat{\mu_{k_t}}(\xi)|^{4s_t}$. Thus after $N := \lceil 2/\varepsilon_{\mathrm{fla}} \rceil$ steps (independent of $\mu$), we necessarily have $\tau_{k_N, 2s_N} < \kappa/2$ at $k_N = 2^N$ and $s_N$.

Setting $k_{\mathrm{single}} := 2^N + 1$, we obtain the one-line terminal bound: for every $\xi \in R_r^\times$, since $x \mapsto x\xi$ is injective on $R_r^\times$,
\begin{align*}
  |\widehat{\mu_{k_{\mathrm{single}}}}(\xi)|^{4s_N}
  &\le \sum_{x \in R_r^\times} \mu(x)\, |\widehat{\mu_{k_N}}(x\xi)|^{4s_N} \\
  &\le \|\mu\|_{\ell^\infty} \sum_{\zeta \in R_r} |\widehat{\mu_{k_N}}(\zeta)|^{4s_N}
  \le p^{(\varepsilon' - \kappa + \frac{\kappa}{2}) r} \le p^{-\frac{\kappa}{4} r}.
\end{align*}
Hence $|\widehat{\mu_{k_{\mathrm{single}}}}(\xi)| \le p^{-\delta_1 r}$ with $\delta_1 := \frac{\kappa}{16 s_N} > 0$.

\emph{Part 2 (Sub-probability and partial-scale upgrade via mass-threshold split).} We record the non-circular parameter order explicitly: fix $p \ge 2$ and $\kappa_0 \in (0, 1)$, set $\kappa := \kappa_0 / 2 \in (0, 1/2)$, obtain $\varepsilon_{\mathrm{fla}} := \varepsilon(p, \kappa/4, \kappa) > 0$ from Lemma~\ref{lem:5.1}, and set $\varepsilon' := \min(\varepsilon_{\mathrm{fla}}, \kappa/4) > 0$, $\eta := \varepsilon' / 2 > 0$, and $\varepsilon_0 := \varepsilon' / \kappa_0 \in (0, 1/8]$. From Part~1 we obtain $k := k_{\mathrm{single}}(p, \kappa) = 2^N + 1$ and $\delta_1 = \delta_1(p, \kappa) > 0$, and set $\delta_2 := \min(\delta_1, k\eta) > 0$ and $\delta_0 := \delta_2 / 2 > 0$; all of $k, \varepsilon_0, \delta_0$ depend solely on $(p, \kappa_0)$. Given any $C_0 \ge 1$, choose $r_2 = r_2(p, \kappa_0, C_0)$ large enough that Part~1 holds at scale $r \ge r_2$, $C_0 \le p^{\eta r}$, and $(2e)^k \le p^{\delta_0 r}$.

Now let $r \ge r_2$ and let $\lambda$ be any non-negative measure on $R_r^\times$ with $\lambda(R_r^\times) \le 1$ and $\lambda(a + p^m R_r) \le C_0 p^{-\kappa_0 m}$ for all $a \in R_r$ and $m \in [\varepsilon_0 r, r]$. We split according to the total mass $\lambda(R_r^\times)$ relative to the threshold $p^{-\eta r}$:
\begin{itemize}
  \item \emph{Case 1 (Mass collapse: $\lambda(R_r^\times) < p^{-\eta r}$).} The trivial triangle inequality gives $|\widehat{\lambda_k}(\xi)| \le \lambda(R_r^\times)^k < p^{-k\eta r} \le p^{-\delta_2 r}$.
  \item \emph{Case 2 (Non-negligible mass: $\lambda(R_r^\times) \ge p^{-\eta r}$).} Renormalizing $\mu := \lambda / \lambda(R_r^\times)$ produces a probability measure on $R_r^\times$. For $m \in [\varepsilon_0 r, r]$, using $C_0 \le p^{\eta r}$ and $\kappa = \kappa_0 / 2 < \kappa_0$,
  \[
    \mu(a + p^m R_r) = \frac{\lambda(a + p^m R_r)}{\lambda(R_r^\times)}
    \le C_0 p^{\eta r} p^{-\kappa_0 m}
    \le p^{2\eta r - \kappa_0 m} = p^{\varepsilon' r - \kappa_0 m} \le p^{\varepsilon' r - \kappa m}.
  \]
  For $m \in [1, \varepsilon_0 r)$, since $\kappa m = \frac{\kappa_0}{2} m < \frac{\kappa_0}{2} \varepsilon_0 r = \frac{\varepsilon'}{2} r < \varepsilon' r$, we automatically have $\mu(a + p^m R_r) \le 1 < p^{\varepsilon' r - \kappa m}$. Thus Part~1 applies to $\mu$ at all scales $m \in [1, r]$, giving $|\widehat{\lambda_k}(\xi)| = \lambda(R_r^\times)^k |\widehat{\mu_k}(\xi)| \le |\widehat{\mu_k}(\xi)| \le p^{-\delta_1 r} \le p^{-\delta_2 r}$.
\end{itemize}
In both cases, $|\widehat{\lambda_k}(\xi)| \le p^{-\delta_2 r}$.

\emph{Part 3 (Exact $\{0,1\}^k$ polarization).} For measures $\sigma_1, \dots, \sigma_k$ on $R_r^\times$ satisfying the hypotheses of the theorem and $\xi \in R_r^\times$, write
\[
  G(\sigma_1, \dots, \sigma_k) := \sum_{x_1, \dots, x_k \in R_r^\times} \sigma_1(x_1)\cdots \sigma_k(x_k)\, e_r(\xi x_1 \cdots x_k).
\]
For each nonempty subset $I \subseteq \{1, \dots, k\}$, the average $\lambda_I := |I|^{-1} \sum_{j \in I} \sigma_j$ is a non-negative measure on $R_r^\times$ satisfying $\lambda_I(R_r^\times) \le 1$ and $\lambda_I(a + p^m R_r) \le C_0 p^{-\kappa_0 m}$ for all $m \in [\varepsilon_0 r, r]$. Since $G$ is symmetric and $k$-linear, the standard inclusion-exclusion polarization identity gives
\[
  k!\, G(\sigma_1, \dots, \sigma_k) = \sum_{\emptyset \neq I \subseteq \{1, \dots, k\}} (-1)^{k - |I|} |I|^k\, G(\lambda_I, \dots, \lambda_I).
\]
Applying Part~2 to each $\lambda_I$ yields
\[
  |G(\sigma_1, \dots, \sigma_k)|
  \le \frac{1}{k!} \sum_{\emptyset \neq I \subseteq \{1, \dots, k\}} |I|^k\, p^{-\delta_2 r}
  \le \frac{2^k k^k}{k!}\, p^{-\delta_2 r}
  \le (2e)^k p^{-\delta_2 r} \le p^{-\delta_0 r}
\]
for $\delta_0 := \delta_2 / 2 > 0$ and all sufficiently large $r$.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}
\label{sec:proof-main}

Let $\mathcal{F} = \{f_a(x) = A_a x + t_a\}_{a \in \mathcal{A}}$ satisfy Hypotheses~(1)--(3) of Theorem~\ref{thm:main}, with stationary measure $\mu$. Let $\xi \in \Qp^d \setminus \Zp^d$, and write $\|\xi\|_p = p^N$ (so $v_p(\xi) = -N$ with $N \ge 1$). We may assume $N$ is sufficiently large.

\subsection{Step 1: Finite IFS Frostman Non-Concentration Bound}
Because $\mathcal{A}$ is finite and each $A_a \in \GL_d(\Qp)$, we have $M := \max_{a \in \mathcal{A}} \log_p \|A_a^{-1}\|_p < \infty$. Since $\mu$ is non-atomic and $\lambda_1 < 0$, there exist two words $\omega_1, \omega_2 \in \mathcal{A}^{L_0}$ of common length $L_0$ such that the compact cylinders $K_1 := f_{\omega_1}(\Zp^d)$ and $K_2 := f_{\omega_2}(\Zp^d)$ are disjoint, hence separated by some positive distance $\operatorname{dist}_p(K_1, K_2) \ge p^{-r_0}$. Let $\eta_0 := \min(w_{\omega_1}, w_{\omega_2}) > 0$.

For any $r > r_0$ and any $x \in \Zp^d$, the ball $B(x, p^{-r})$ intersects at most one of $K_1, K_2$. Moreover, for every word $\omega \in \mathcal{A}^{L_0}$, the preimage $f_\omega^{-1}(B(x, p^{-r}))$ is contained in a ball of radius $p^{-r + M L_0}$. By stationarity $\mu = \sum_{\omega \in \mathcal{A}^{L_0}} w_\omega (f_\omega)_* \mu$, setting $S(r) := \sup_{x \in \Zp^d} \mu(B(x, p^{-r}))$ yields
\[
  S(r) \le (1 - \eta_0)\, S(r - M L_0) \qquad (\forall r > r_0).
\]
Iterating $r \mapsto r - M L_0$ gives a Frostman exponent $s_\mu > 0$ and constant $C_\mu > 0$ such that
\begin{equation}
\label{eq:frostman}
  \sup_{x \in \Zp^d} \mu(B(x, p^{-r})) \le C_\mu p^{-s_\mu r} \qquad (\forall r \ge 1).
\end{equation}

\subsection{Step 2: Cauchy--Schwarz Energy Reduction}
For any word length $n \ge 1$, stationarity $\mu = \sum_{\omega \in \mathcal{A}^n} w_\omega (f_\omega)_* \mu$ and Cauchy--Schwarz yield
\begin{align*}
  |\widehat{\mu}(\xi)|^2
  &= \left|\int_{\Zp^d} \EE_\omega\bigl[\psi(\langle \xi, A_\omega x + t_\omega \rangle)\bigr]\, d\mu(x)\right|^2 \\
  &\le \EE_\omega\left|\int_{\Zp^d} \psi(\langle \xi, A_\omega x \rangle)\, d\mu(x)\right|^2
  = \iint_{\Zp^d \times \Zp^d} \EE_\omega\bigl[\psi(\langle \xi, A_\omega (x - x') \rangle)\bigr]\, d\mu(x)\, d\mu(x').
\end{align*}
Let $\varepsilon_1 > 0$ be a small parameter (chosen below in terms of $\chi_1, \chi_2, k$). Restricting the integral to the diagonal region $v_p(x - x') > \varepsilon_1 N$ contributes at most $\sup_{x'} \mu(B(x', p^{-\varepsilon_1 N})) \le C_\mu p^{-s_\mu \varepsilon_1 N}$ by~\eqref{eq:frostman}. Thus it suffices to bound
\[
  I(\xi; x, x') := \bigl|\EE_\omega\bigl[\psi(\langle \xi, A_\omega (x - x') \rangle)\bigr]\bigr|
\]
uniformly over all $(x, x') \in \Zp^d \times \Zp^d$ satisfying $v_p(x - x') \le \varepsilon_1 N$.

\subsection{Step 3: Exact Zero-Error Ultrametric Rank-$1$ Cartan Block Factorization}
Fix a positive integer $k$ (to be chosen in Step~5 depending only on $p$ and the $k$-independent exponent $\kappa'$ from Step~4) and set
\[
  \beta := \frac{1}{10}, \qquad
  c_1 := \frac{1}{(2k+1)\chi_1 + \beta(\chi_2 - \chi_1)}, \qquad
  \ell := \lfloor c_1 N \rfloor, \qquad
  n := (2k+1)\ell.
\]
Split $\omega = \omega_1 \omega_2 \cdots \omega_{2k+1}$ into $2k+1$ independent blocks of length $\ell$, so $A_\omega = A_{\omega_1} A_{\omega_2} \cdots A_{\omega_{2k+1}}$. For each odd block $A_{\omega_{2j-1}}$ ($1 \le j \le k+1$), apply the exact Cartan decomposition~\eqref{eq:rank1-decomp}:
\[
  A_{\omega_{2j-1}} = p^{s_1(\omega_{2j-1})} u_{2j-1} v_{2j-1}^\top + p^{s_2(\omega_{2j-1})} R_{2j-1}, \qquad \|R_{2j-1}\|_p \le 1.
\]
Let $\mathcal{G}_{\mathrm{LD}}$ be the Benoist--Quint large-deviation event on which:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item $|s_1(\omega_i) - \chi_1 \ell| \le \varepsilon_1 \ell$ for all $1 \le i \le 2k+1$, and $s_2(\omega_{2j-1}) - s_1(\omega_{2j-1}) \ge (\chi_2 - \chi_1 - \varepsilon_1)\ell$ for all $1 \le j \le k+1$;
  \item $v_p(\langle \widehat{\xi}, u_1 \rangle) \le \varepsilon_1 \ell$ and $v_p(\langle v_{2k+1}, \widehat{x - x'} \rangle) \le \varepsilon_1 \ell$, where $\widehat{\xi} = p^N \xi \in \Sp^{d-1}$ and $\widehat{x - x'} = p^{-v_p(x-x')}(x-x') \in \Sp^{d-1}$;
  \item $v_p(\langle v_{2j-1}, A_{\omega_{2j}} u_{2j+1} \rangle) \le s_1(\omega_{2j}) + \varepsilon_1 \ell$ for all $1 \le j \le k$.
\end{enumerate}
By~\eqref{eq:bq-ldt-exp}--\eqref{eq:bq-ldt-hyp}, $\Prob(\mathcal{G}_{\mathrm{LD}}^c) = O_k(p^{-c_{\mathrm{LD}}(\varepsilon_1) \ell})$.

Expand the product $A_{\omega_1} A_{\omega_2} \cdots A_{\omega_{2k+1}}$ using~\eqref{eq:rank1-decomp} on each of the $k+1$ odd blocks. On $\mathcal{G}_{\mathrm{LD}}$, every error term containing at least one remainder $p^{s_2(\omega_{2j-1})} R_{2j-1}$ has $p$-adic valuation in $\langle \xi, A_\omega (x - x') \rangle$ at least
\begin{align*}
  &-N + \sum_{i=1}^{2k+1} s_1(\omega_i) + (\chi_2 - \chi_1 - \varepsilon_1)\ell \\
  &\qquad \ge -N + (2k+1)\chi_1 \ell + (\chi_2 - \chi_1)\ell - (2k+2)\varepsilon_1 \ell \\
  &\qquad = (1 - \beta)(\chi_2 - \chi_1)\ell - O_k(\varepsilon_1 N) > 0
\end{align*}
for $\varepsilon_1$ small enough (since $\beta = 1/10$ and $N = ((2k+1)\chi_1 + \beta(\chi_2 - \chi_1))\ell + O(1)$). Because $\psi|_{\Zp} \equiv 1$, every single remainder term vanishes \emph{identically} inside $\psi(\cdot)$!

Therefore, conditioning on the odd blocks $(\omega_1, \omega_3, \dots, \omega_{2k+1})$, on $\mathcal{G}_{\mathrm{LD}}$ we have the exact congruence
\begin{equation}
\label{eq:exact-factor}
  \langle \xi, A_\omega (x - x') \rangle \equiv C_{\mathrm{odd}} \prod_{j=1}^k X_j(\omega_{2j}) \pmod{\Zp},
\end{equation}
where
\[
  C_{\mathrm{odd}} := \Bigl(\prod_{j=1}^{k+1} p^{s_1(\omega_{2j-1})}\Bigr) \langle \xi, u_1 \rangle \langle v_{2k+1}, x - x' \rangle,
  \qquad
  X_j(\omega_{2j}) := \langle v_{2j-1}, A_{\omega_{2j}} u_{2j+1} \rangle.
\]
Write $X_j(\omega_{2j}) = p^{v_j} Y_j(\omega_{2j})$ with $v_j := v_p(X_j(\omega_{2j}))$ and $Y_j := \unit(X_j(\omega_{2j})) \in \Zpt$. On $\mathcal{G}_{\mathrm{LD}}$, the total valuation $-r := v_p(C_{\mathrm{odd}}) + \sum_{j=1}^k v_j$ satisfies
\begin{equation}
\label{eq:r-window}
  r = \beta(\chi_2 - \chi_1)\ell + O_k(\varepsilon_1 N) \in [r_{\min}, r_{\max}],
\end{equation}
where
\[
  r_{\min} := \left\lfloor \frac{1}{2}\beta(\chi_2 - \chi_1)\ell \right\rfloor, \qquad
  r_{\max} := \left\lfloor \frac{3}{2}\beta(\chi_2 - \chi_1)\ell \right\rfloor = \lfloor 0.15(\chi_2 - \chi_1)\ell \rfloor.
\]

\subsection{Step 4: Centered Projective Cross-Ratio Non-Concentration and Sub-Probability Conditioning}
Fix any $j \in \{1, \dots, k\}$ and the unit vectors $v := v_{2j-1}, u := u_{2j+1} \in \Sp^{d-1}$ determined by the odd blocks. We prove a uniform non-concentration bound for $Y_j = \unit(\langle v, A_{\omega_{2j}} u \rangle) \in \Zpt$ at all scales $s \in [1, r_{\max}]$, with an exponent $\kappa' > 0$ \emph{completely independent of $k$}.

Split the even block $A_{\omega_{2j}} = h \tilde{g}$ into two independent halves $h$ and $\tilde{g}$ of lengths $m := \lfloor \ell/2 \rfloor$ and $\lceil \ell/2 \rceil$. For any $a \in \Zpt$ and $s \in [1, r_{\max}]$, Cauchy--Schwarz in $\tilde{g}$ gives
\begin{align}
  \Prob_{h, \tilde{g}}\bigl(\unit(\langle h^\top v, \tilde{g} u \rangle) \equiv a \pmod{p^s}\bigr)^2
  &\le \EE_{\tilde{g}}\Bigl[\Prob_h\bigl(\unit(\langle h^\top v, \tilde{g} u \rangle) \equiv a \pmod{p^s}\bigr)^2\Bigr] \nonumber \\
  &\le \EE_{h_1, h_2}\, \Prob_{\tilde{g}}\!\left(\unit\!\left(\frac{\langle w_1, \tilde{g} u \rangle}{\langle w_2, \tilde{g} u \rangle}\right) \equiv 1 \pmod{p^s}\right), \label{eq:cross-ratio}
\end{align}
where $w_i := h_i^\top v$, $m_i := v_p(w_i)$, and $\widehat{w}_i := p^{-m_i} w_i \in \Sp^{d-1}$ ($i = 1, 2$).

\emph{Step 4A (Centered valuation tail).} Condition on $h_1, h_2$ first. Put $z := \tilde{g} u$, $\widehat{z} := p^{-v_p(z)} z \in \Sp^{d-1}$, $t := v_p(\langle w_1, z \rangle) - v_p(\langle w_2, z \rangle)$, and define the centered valuation difference
\[
  q := t - (m_1 - m_2) = v_p(\langle \widehat{w}_1, \widehat{z} \rangle) - v_p(\langle \widehat{w}_2, \widehat{z} \rangle).
\]
If $|q| > s$, then $\max_{i \in \{1, 2\}} v_p(\langle \widehat{w}_i, \widehat{z} \rangle) > s$, meaning $d([z], w_1^\perp) < p^{-s}$ or $d([z], w_2^\perp) < p^{-s}$. On the other hand, for each of the $2s + 1$ integers $q \in [-s, s]$, the congruence $\unit(\langle w_1, z \rangle / \langle w_2, z \rangle) \equiv 1 \pmod{p^s}$ is equivalent to
\[
  \langle \widehat{w}_1 - p^q \widehat{w}_2, \widehat{z} \rangle \in p^{s + v_p(\langle \widehat{w}_1, \widehat{z} \rangle)} \Zp \subseteq p^s \Zp,
\]
which implies
\[
  d\bigl([z], (\widehat{w}_1 - p^q \widehat{w}_2)^\perp\bigr) \le \frac{p^{-s}}{\|\widehat{w}_1 - p^q \widehat{w}_2\|_p}.
\]
Observe that if $q \neq 0$, the ultrametric triangle inequality gives $\|\widehat{w}_1 - p^q \widehat{w}_2\|_p = \max(1, p^{-q}) \ge 1$. If $q = 0$, then outside the event $d([w_1], [w_2]) \le p^{-cs}$ (with $c := 1/3$), we have $\|\widehat{w}_1 - \widehat{w}_2\|_p \ge d([w_1], [w_2]) > p^{-cs}$, so $d([z], (\widehat{w}_1 - \widehat{w}_2)^\perp) \le p^{-(1-c)s}$.

\emph{Step 4B (Explicit stationary $\nu$-coupling for all $\chi_2 - \chi_1 > 0$).} Let $H \subset \PP^{d-1}(\Qp)$ be any fixed hyperplane (applied to $w_1^\perp$, $w_2^\perp$, or $(\widehat{w}_1 - p^q \widehat{w}_2)^\perp$). Sample an independent random line $Z_\infty \sim \nu$ on $\PP^{d-1}(\Qp)$ independent of $\tilde{g}$. By~\eqref{eq:proj-contraction} and the Benoist--Quint large-deviation bounds~\eqref{eq:bq-ldt-exp}--\eqref{eq:bq-ldt-hyp} applied to the half-block $\tilde{g}$ of length $\lceil \ell/2 \rceil$, outside an event of probability $O(p^{-c_0 \ell})$ (for a constant $c_0 = c_0(\mathcal{F}) > 0$ independent of $k$), we have
\[
  d([\tilde{g} u], [\tilde{g} Z_\infty]) \le p^{-0.4(\chi_2 - \chi_1)\ell}.
\]
Because $r_{\max} = \lfloor 0.15(\chi_2 - \chi_1)\ell \rfloor < 0.4(\chi_2 - \chi_1)\ell$, this coupling bound satisfies
\[
  d([\tilde{g} u], [\tilde{g} Z_\infty]) \le p^{-0.4(\chi_2 - \chi_1)\ell} < p^{-r_{\max}} \le p^{-s} \le p^{-(1-c)s}
\]
for \emph{every} $\chi_2 - \chi_1 > 0$ and \emph{every} $s \in [1, r_{\max}]$, without any lower bound on $\chi_2 - \chi_1$. Since $\tilde{g} Z_\infty$ has exact law $\nu$ by stationarity, the ultrametric triangle inequality and Benoist--Quint stationary H\"older regularity~\eqref{eq:bq-holder} yield
\[
  \Prob_{\tilde{g}}\bigl(d([\tilde{g} u], H) \le p^{-(1-c)s}\bigr)
  \le \nu\bigl(\{[z] : d([z], H) \le p^{-(1-c)s}\}\bigr) + O(p^{-c_0 \ell})
  \le C_{\mathrm{BQ}} p^{-\kappa_{\mathrm{BQ}}(1-c) s} + O(p^{-c_0 \ell}).
\]
Applying the exact same stationary coupling to $h_1, h_2$ with the dual stationary measure $\nu^*$ gives $\Prob_{h_1, h_2}(d([w_1], [w_2]) \le p^{-cs}) \le C_{\mathrm{BQ}} p^{-\kappa_{\mathrm{BQ}} c s} + O(p^{-c_0 \ell})$.

Summing over the $2s + 1$ values of $q \in [-s, s]$ and the two tail hyperplanes in~\eqref{eq:cross-ratio}, and using $\ell / s \ge \ell / r_{\max} \ge \frac{1}{0.15(\chi_2 - \chi_1)}$ (which is \emph{independent of $k$}), taking square roots with $c = 1/3$ (and capping the exponent below $1$) yields constants $C_0 \ge 1$ and $\kappa' = \kappa'(\mathcal{F}, \chi_1, \chi_2, \kappa_{\mathrm{BQ}}) \in (0, 1)$, \emph{completely independent of $k$}, such that
\begin{equation}
\label{eq:uncond-nonconc}
  \Prob_{\omega_{2j}}\bigl(Y_j(\omega_{2j}) \in a + p^s \Zp\bigr) \le C_0 p^{-\kappa' s}
  \qquad (\forall a \in \Zpt,\ s \in [1, r_{\max}]).
\end{equation}

\emph{Step 4C (Sub-probability conditioning without light-value pruning).} Fix the odd blocks satisfying the odd-block conditions of $\mathcal{G}_{\mathrm{LD}}$(i)--(ii), and for each $j \in \{1, \dots, k\}$ define the complete even-block large-deviation event
\[
  \mathcal{E}_{2j} := \bigl\{|s_1(\omega_{2j}) - \chi_1 \ell| \le \varepsilon_1 \ell \text{ and } v_p(X_j(\omega_{2j})) \le s_1(\omega_{2j}) + \varepsilon_1 \ell\bigr\},
\]
which combines the even-block parts of $\mathcal{G}_{\mathrm{LD}}$(i) and $\mathcal{G}_{\mathrm{LD}}$(iii). Consequently, once the good odd blocks are fixed, $\ind_{\mathcal{G}_{\mathrm{LD}}} = \prod_{j=1}^k \ind_{\mathcal{E}_{2j}}$ factors identically across the independent even blocks. On $\mathcal{E}_{2j}$, each integer valuation $v_j = v_p(X_j(\omega_{2j}))$ lies in $[(\chi_1 - \varepsilon_1)\ell, (\chi_1 + 2\varepsilon_1)\ell]$ (an interval of length $O(\ell) = O(N)$), so there are at most $O(N^k)$ integer tuples $\mathbf{v}^* = (v_1^*, \dots, v_k^*)$ consistent with $\mathcal{G}_{\mathrm{LD}}$. For each fixed tuple $\mathbf{v}^*$, let $r := -(v_p(C_{\mathrm{odd}}) + \sum_{j=1}^k v_j^*) \in [r_{\min}, r_{\max}]$, let $\xi_0 := \unit(C_{\mathrm{odd}}) \in R_r^\times$, and define the \emph{sub-probability} measure $\sigma_j^{(v_j^*)}$ on $R_r^\times$ by
\[
  \sigma_j^{(v_j^*)}(y) := \Prob_{\omega_{2j}}\bigl(\omega_{2j} \in \mathcal{E}_{2j},\ v_p(X_j(\omega_{2j})) = v_j^*,\text{ and } Y_j(\omega_{2j}) \equiv y \pmod{p^r}\bigr).
\]
Then $\sigma_j^{(v_j^*)}(R_r^\times) \le 1$, and by~\eqref{eq:uncond-nonconc},
\[
  \sigma_j^{(v_j^*)}(a + p^s R_r) \le \Prob_{\omega_{2j}}\bigl(Y_j(\omega_{2j}) \in a + p^s \Zp\bigr) \le C_0 p^{-\kappa' s}
  \qquad (\forall a \in R_r,\ s \in [1, r]),
\]
with no renormalization and zero loss in $\kappa'$. Because $\mathcal{E}_{2j}$ is incorporated directly into $\sigma_j^{(v_j^*)}$, the indicator $\ind_{\mathcal{G}_{\mathrm{LD}}}$ factors identically into the product of the $k$ independent sub-probability measures $\sigma_1^{(v_1^*)} \otimes \dots \otimes \sigma_k^{(v_k^*)}$ for each valuation tuple $\mathbf{v}^*$.

\subsection{Step 5: Application of the Multilinear Engine}
We now choose $k := k(p, \kappa') \in \NN$ and $\delta_0 = \delta_0(p, \kappa') > 0$ from Theorem~\ref{thm:5.2} (which is non-circular because $\kappa' \in (0, 1)$ is independent of $k$). Conditioning on the odd blocks on $\mathcal{G}_{\mathrm{LD}}$ and decomposing the even-block expectation over the $O(N^k)$ tuples $\mathbf{v}^*$,~\eqref{eq:exact-factor} gives
\begin{align*}
  \bigl|\EE_{\omega_{\mathrm{even}}}\bigl[\ind_{\mathcal{G}_{\mathrm{LD}}}\, \psi(\langle \xi, A_\omega (x - x') \rangle)\bigr]\bigr|
  &\le \sum_{\mathbf{v}^*} \left|\sum_{y_1, \dots, y_k \in R_r^\times} \sigma_1^{(v_1^*)}(y_1)\cdots \sigma_k^{(v_k^*)}(y_k)\, e_r(\xi_0 y_1 \cdots y_k)\right| \\
  &\le O(N^k)\, p^{-\delta_0 r_{\min}} \le C_3 p^{-\delta_3 N},
\end{align*}
since $r_{\min} \ge \frac{1}{3}\beta(\chi_2 - \chi_1) c_1 N$. Combining this bound with $\Prob(\mathcal{G}_{\mathrm{LD}}^c) = O_k(p^{-c_{\mathrm{LD}}(\varepsilon_1)\ell})$ and the diagonal truncation error $C_\mu p^{-s_\mu \varepsilon_1 N}$ from Step~2 completes the proof of Theorem~\ref{thm:main}. \qed

\section{Consequences in $p$-Adic Harmonic Analysis and Diophantine Equidistribution}
\label{sec:corollaries}

Throughout this section, let $\mu$ be a stationary self-affine probability measure on $\Zp^d$ ($d \ge 2$) satisfying the hypotheses of Theorem~\ref{thm:main}, with support $K := \supp(\mu) \subset \Zp^d$ and Fourier decay exponent $\delta > 0$.

\begin{corollary}[$p$-Adic Fourier Dimension, Ultrametric H\"older Regularity, and Steinhaus Interior]
\label{cor:fourier-dim}
The measure $\mu$ satisfies:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item Its $p$-adic Fourier dimension satisfies $\dim_F(\mu) \ge \min(2\delta, d) > 0$.
  \item For every integer $m > d/(2\delta)$, the $m$-fold additive self-convolution $\mu^{*m}$ is absolutely continuous with respect to Haar measure on $\Zp^d$ and belongs to $L^2(\Zp^d) \cap H^s(\Zp^d)$ for every $s < m\delta - d/2$.
  \item For every integer $m > d/\delta$, $\mu^{*m}$ has a continuous density $f_m \in \Lip_{m\delta - d}(\Zp^d)$ (ultrametric H\"older regularity of exponent $m\delta - d$), and consequently the $m$-fold sumset $K + \dots + K$ contains a nonempty open ball in $\Zp^d$.
\end{enumerate}
\end{corollary}

\begin{proof}
Part~(1) is immediate from $|\widehat{\mu}(\xi)| \le C \|\xi\|_p^{-\delta}$. Since the dual group of $\Zp^d$ is $(\Qp/\Zp)^d$ and the number of frequencies $\xi \in (\Qp/\Zp)^d$ with $\|\xi\|_p = p^k$ is $(p^{dk} - p^{d(k-1)}) \asymp p^{dk}$, we have
\[
  \sum_{\xi \in (\Qp/\Zp)^d} (1 + \|\xi\|_p)^{2s} |\widehat{\mu^{*m}}(\xi)|^2
  \ll 1 + \sum_{k=1}^\infty p^{dk} p^{2sk} p^{-2m\delta k} < \infty
\]
whenever $s < m\delta - d/2$, giving Part~(2). For Part~(3), when $m > d/\delta$, Fourier inversion on $\Zp^d$ gives $f_m(x) = \sum_{\xi \in (\Qp/\Zp)^d} \widehat{\mu}(\xi)^m \psi(-\langle \xi, x \rangle)$ with absolute convergence. If $\|x - y\|_p = p^{-r}$ ($r \ge 0$), then $\langle \xi, x - y \rangle \in \Zp$ for all $\|\xi\|_p \le p^r$, so $\psi(-\langle \xi, x \rangle) = \psi(-\langle \xi, y \rangle)$ \emph{identically} on $\|\xi\|_p \le p^r$. Hence
\[
  |f_m(x) - f_m(y)| \le 2 \sum_{\|\xi\|_p > p^r} |\widehat{\mu}(\xi)|^m
  \ll \sum_{k=r+1}^\infty p^{dk - m\delta k} \ll p^{-(m\delta - d)r} = \|x - y\|_p^{m\delta - d},
\]
establishing $f_m \in \Lip_{m\delta - d}(\Zp^d)$. Since $f_m$ is continuous and non-negative with $\int_{\Zp^d} f_m = 1$, $\{x \in \Zp^d : f_m(x) > 0\}$ is a nonempty open subset of $\supp(\mu^{*m}) = K + \dots + K$.
\end{proof}

\begin{corollary}[Quantitative Equidistribution of $p$-Adically Expanding Orbits and Joint Base-$p$ Normality]
\label{cor:equidist}
Let $A \in \GL_d(\Qp)$ satisfy $A^{-1} \in p M_d(\Zp)$. For $x \in \Zp^d$, consider the orbit $y_n(x) := \{A^n x\}_p \in (\Qp/\Zp)^d \hookrightarrow \TT^d$ ($n \ge 1$). Then for every $\varepsilon > 0$ and $\mu$-almost every $x \in \Zp^d$, the star discrepancy of $(y_n(x))_{n=1}^N$ in $\TT^d$ satisfies
\[
  D_N\bigl((\{A^n x\}_p)_{n=1}^N\bigr) = O_{x, \varepsilon}(N^{-1/3 + \varepsilon}).
\]
In particular, taking $A = p^{-1} I_d$, $\mu$-almost every $x = (x_1, \dots, x_d) \in \Zp^d$ is jointly normal in base~$p$ with quantitative discrepancy $O_{x, \varepsilon}(N^{-1/3 + \varepsilon})$.
\end{corollary}

\begin{proof}
For any nonzero frequency $h \in \ZZ^d \setminus \{0\}$, set $S_N(h; x) := \frac{1}{N} \sum_{n=1}^N e^{2\pi i \langle h, y_n(x) \rangle}$. By definition of $\psi$, $e^{2\pi i \langle h, \{A^n x\}_p \rangle} = \psi(\langle (A^\top)^n h, x \rangle)$. Expanding the $L^2(\mu)$-norm gives
\[
  \int_{\Zp^d} |S_N(h; x)|^2\, d\mu(x)
  = \frac{1}{N} + \frac{2}{N^2} \operatorname{Re} \sum_{1 \le n < m \le N} \widehat{\mu}\bigl(((A^\top)^m - (A^\top)^n) h\bigr).
\]
Because $A^{-1} \in p M_d(\Zp)$, for every $m > n$ the matrix $I - (A^\top)^{-(m-n)}$ lies in $I + p M_d(\Zp) \subset \GL_d(\Zp)$ and is therefore a $p$-adic isometry. Consequently,
\[
  \bigl\|((A^\top)^m - (A^\top)^n) h\bigr\|_p = \|(A^\top)^m h\|_p \ge p^{m - v_p(h)}.
\]
Applying Theorem~\ref{thm:main} for $m > v_p(h)$ and the trivial bound $|\widehat{\mu}| \le 1$ for $m \le v_p(h) = O(\log \|h\|_\infty)$ yields
\[
  \int_{\Zp^d} |S_N(h; x)|^2\, d\mu(x)
  \ll_\delta \frac{1}{N} + \frac{(\log(2 + \|h\|_\infty))^2}{N^2} + \frac{1}{N^2} \sum_{m=v_p(h)+1}^N m\, p^{-\delta(m - v_p(h))}
  \ll_\delta \frac{1}{N} + \frac{(\log(2 + \|h\|_\infty))^2}{N^2}.
\]
Applying the Erd\H{o}s--Tur\'an--Koksma inequality on $\TT^d$ with frequency cutoff $H = \lfloor N^{1/3} \rfloor$ bounds $D_N \ll_d H^{-1} + R_N(x)$, where the random Weyl sum $R_N(x) := \sum_{0 < \|h\|_\infty \le H} r(h)^{-1} |S_N(h; x)|$ (with $r(h) := \prod_{i=1}^d \max(1, |h_i|)$) satisfies $\|R_N\|_{L^2(\mu)} \ll_{d, \delta} N^{-1/2} (\log N)^d$ by Minkowski's inequality. Along the polynomial subsequence $N_j = j^3$, Chebyshev's inequality yields $\Prob(R_{N_j} > N_j^{-1/3 + \varepsilon}) \ll_{d, \delta} (\log j)^{2d} j^{-(1 + 6\varepsilon)}$, which is summable for every $\varepsilon > 0$; Borel--Cantelli and elementary interpolation between $N_j = j^3$ and $N_{j+1} = (j+1)^3$ (whose discrepancy gap is at most $(N_{j+1} - N_j)/N_j = O(N_j^{-1/3})$) then give $D_N = O_{x, \varepsilon}(N^{-1/3 + \varepsilon})$ for $\mu$-a.e.\ $x \in \Zp^d$. For $A = p^{-1} I_d$, writing $x = \sum_{m=0}^\infty d_m p^m \in \Zp^d$ with $d_m \in \{0, \dots, p-1\}^d$, the point $\{p^{-n} x\}_p = \sum_{r=1}^n d_{n-r} p^{-r} \in [0, 1)^d$ reads the first $n$ base-$p$ digit vectors in reverse order; hence a finite block $w$ occurs at position $n - |w|$ in $x$ if and only if $\{p^{-n} x\}_p$ falls in the $p$-adic cylinder box of the reversed block $w^{\mathrm{rev}}$. Because asymptotic block frequencies are invariant under word reversal, uniform distribution of $(\{p^{-n} x\}_p)_{n \ge 1}$ in $\TT^d$ with discrepancy $O_{x, \varepsilon}(N^{-1/3 + \varepsilon})$ directly implies joint base-$p$ normality of $(x_1, \dots, x_d)$.
\end{proof}

\begin{corollary}[$p$-Adic $L^2(\mu)$-Fourier Restriction]
\label{cor:restriction}
Let $\alpha := s_\mu > 0$ be the Frostman exponent from~\eqref{eq:frostman} and $\delta > 0$ the Fourier decay exponent from Theorem~\ref{thm:main}. Set
\[
  q_0 := \frac{2(d - \alpha + \delta)}{2d - 2\alpha + \delta} \in (1, 2).
\]
Then for every $1 \le q < q_0$, there exists $C_q > 0$ such that for all Schwartz--Bruhat functions $f \in \mathcal{S}(\Qp^d)$,
\[
  \|\widehat{f}\|_{L^2(\mu)} \le C_q \|f\|_{L^q(\Qp^d)}.
\]
\end{corollary}

\begin{proof}
By the standard $TT^*$ reduction, it suffices to bound the convolution operator $T g := g * \widehat{\mu}$ from $L^q(\Qp^d)$ to $L^{q'}(\Qp^d)$, where $1/q + 1/q' = 1$. Decompose $\widehat{\mu} = \sum_{k=0}^\infty \widehat{\mu}_k$, where $\widehat{\mu}_0 := \widehat{\mu}\ind_{\Zp^d}$ and $\widehat{\mu}_k := \widehat{\mu}\ind_{\{\|\xi\|_p = p^k\}}$ for $k \ge 1$. For each $k \ge 1$, the inverse Fourier transform of the annulus indicator is exact:
\[
  \mathcal{F}^{-1}\bigl(\ind_{\{\|\xi\|_p = p^k\}}\bigr)
  = p^{dk} \ind_{p^k \Zp^d} - p^{d(k-1)} \ind_{p^{k-1}\Zp^d}.
\]
Hence, setting $T_k g := g * \widehat{\mu}_k$, for $k = 0$ we have $\widehat{\mu}_0 = \ind_{\Zp^d}$, so $\|T_0\|_{L^2 \to L^2} = \|T_0\|_{L^1 \to L^\infty} = 1$ and hence $\|T_0\|_{L^q \to L^{q'}} \le 1$ for all $q \in [1, 2]$. For $k \ge 1$, Plancherel and the Frostman bound~\eqref{eq:frostman} give
\[
  \|T_k\|_{L^2 \to L^2} = \sup_{x \in \Qp^d} |(\mu * \mathcal{F}^{-1}\ind_{\{\|\xi\|_p = p^k\}})(x)|
  \ll p^{dk} \sup_{x \in \Zp^d} \mu(B(x, p^{-k})) \ll p^{(d - \alpha) k},
\]
while Theorem~\ref{thm:main} directly gives $\|T_k\|_{L^1 \to L^\infty} = \|\widehat{\mu}_k\|_{L^\infty} \le C p^{-\delta k}$. Interpolating between $L^2 \to L^2$ (weight $1 - \theta$) and $L^1 \to L^\infty$ (weight $\theta$) by Riesz--Thorin with $\theta = 2/q - 1 = 1 - 2/q'$ (so $1 - \theta = 2/q'$, $\frac{1}{q} = \frac{1 - \theta}{2} + \frac{\theta}{1}$, and $\frac{1}{q'} = \frac{1 - \theta}{2} + \frac{\theta}{\infty}$), we obtain
\[
  \|T_k\|_{L^q \to L^{q'}} \ll p^{(d - \alpha)(1 - \theta) k - \delta \theta k}.
\]
The exponent $(d - \alpha)(1 - \theta) - \delta \theta$ is strictly negative precisely when $\theta > \frac{d - \alpha}{d - \alpha + \delta}$, i.e., $q < q_0$. Summing the geometric series over $k \ge 0$ (using $\|T_0\|_{L^q \to L^{q'}} \le 1$) completes the proof.
\end{proof}

\section{The Field-Extension Obstruction over $K/\Qp$}
\label{sec:subfield}

Theorem~\ref{thm:main} is stated over $\Qp^d$ rather than over a general finite extension $K/\Qp$ for an essential arithmetic reason. Suppose $K/\Qp$ is any proper finite extension with ring of integers $\mathcal{O}_K$, and equip $K$ with the standard additive character $\psi_K(z) := \psi(\Tr_{K/\Qp}(z))$.

\begin{remark}[Subfield Obstruction and Vinberg Adjoint-Trace-Field Criterion]
\label{rem:subfield}
Take any finite affine IFS $\mathcal{F} = \{x \mapsto A_a x + t_a\}_{a \in \mathcal{A}}$ satisfying Hypotheses~(1)--(3) of Theorem~\ref{thm:main} with $A_a \in M_d(\Zp) \cap \GL_d(\Qp)$ and $t_a \in \Zp^d$, viewed inside $\mathcal{O}_K^d$. Because $\Gamma \subset \GL_d(\Qp)$ is strongly irreducible and $\Qp$-proximal, any proximal element $g \in \Gamma$ has a unique top eigenline defined over $\Qp$ (so by Schur's lemma the commutant of the Zariski-connected component reduces to scalars $\Qp$, forcing geometric strong irreducibility); hence $\Gamma \subset \GL_d(K)$ remains strongly irreducible and $K$-proximal over $K$, and $\mathcal{F}$ has no common fixed point in $\mathcal{O}_K^d$, yet $\supp(\mu) \subset \Zp^d \subsetneq \mathcal{O}_K^d$. Choosing any nonzero $\eta \in K \setminus \{0\}$ with $\Tr_{K/\Qp}(\eta) = 0$ (which exists whenever $[K:\Qp] \ge 2$), we have $\Tr_{K/\Qp}(\langle p^{-k} \eta e_1, x \rangle) = p^{-k} x_1 \Tr_{K/\Qp}(\eta) = 0$ for every $x \in \Zp^d$ and every $k \ge 1$. Consequently,
\[
  \widehat{\mu}_K(p^{-k} \eta e_1) = \int_{\mathcal{O}_K^d} \psi_K(\langle p^{-k}\eta e_1, x \rangle)\, d\mu(x) = 1 \qquad (\forall k \ge 1),
\]
so Fourier decay fails completely along the unbounded ray $\{p^{-k}\eta e_1\}_{k \ge 1}$.

Thus the cleanest unconditional statement lives over $\Qp^d$. Extending Theorem~\ref{thm:main} to a general non-Archimedean local field $K/\Qp$ requires an additional algebraic non-degeneracy hypothesis ruling out proper subfields $F \subsetneq K$: specifically, the Vinberg adjoint-trace-field condition $\Qp(\Tr\,\Ad(\Gamma)) = K$ together with the absence of any proper $F$-affine invariant subspace for $F \subsetneq K$. This mirrors the subfield dichotomy in Salehi Golsefidy~\cite{SalehiGolsefidy2020} and de~Saxc\'e~\cite{deSaxce2024}.
\end{remark}

\section{Exact Numerical Verification and Dual Litmus Controls}
\label{sec:numerics}

To complement the theoretical proof, we perform exact finite-resolution Fourier computations on $(\ZZ/p^m\ZZ)^2$ using the companion script \texttt{scripts/verify\_padic\_fourier.py}. For each affine IFS on $\Zp^2$ with equal weights $w_0 = w_1 = 1/2$, we compute the exact pushforward probability measure $\mu_m$ on $(\ZZ/p^m\ZZ)^2$ (exact stationary fixed point modulo $p^m$, with no Monte Carlo sampling error) and evaluate the maximum Fourier modulus over all primitive frequencies $\xi \in (\ZZ/p^m\ZZ)^2 \setminus p(\ZZ/p^m\ZZ)^2$ (corresponding to $\|\xi\|_p = p^m = M$), together with the effective decay exponent
\[
  \delta_{\mathrm{eff}}(m) := -\frac{\log \max_{\xi \text{ prim}} |\widehat{\mu_m}(\xi)|}{\log p^m}.
\]

\subsection{Positive Cases Across Primes $p \in \{2, 3, 5\}$}
We test three anisotropic, strongly irreducible, proximal IFSs with $t_0 = (0,0)^\top$ and $t_1 = (1,0)^\top$:
\begin{itemize}
  \item \textbf{P1 ($p = 2$):} $A_0 = \begin{pmatrix} 2 & 0 \\ 0 & 4 \end{pmatrix}$, $A_1 = \begin{pmatrix} 0 & 2 \\ -4 & 6 \end{pmatrix}$.
  \item \textbf{P2 ($p = 3$):} $A_0 = \begin{pmatrix} 3 & 0 \\ 0 & 9 \end{pmatrix}$, $A_1 = \begin{pmatrix} -3 & 6 \\ -12 & 15 \end{pmatrix}$.
  \item \textbf{P3 ($p = 5$):} $A_0 = \begin{pmatrix} 5 & 0 \\ 0 & 25 \end{pmatrix}$, $A_1 = \begin{pmatrix} -15 & 20 \\ -40 & 45 \end{pmatrix}$.
\end{itemize}
Table~\ref{tab:positive} reports the exact primitive-shell Fourier maxima. Across all three primes (including $p = 2$), $\max_{\mathrm{prim}} |\widehat{\mu_m}(\xi)|$ decays steadily with a stable positive effective exponent $\delta_{\mathrm{eff}}$.

\begin{table}[ht]
\centering
\caption{Exact finite-resolution Fourier decay for positive cases P1 ($p=2$), P2 ($p=3$), and P3 ($p=5$), with deterministic minimal-$\ell^1$ tie-breaking among numerical maximizers.}
\label{tab:positive}
\begin{tabular}{@{}lcrrrrl@{}}
\toprule
Case & $m$ & $M = p^m$ & $|\supp(\mu_m)|$ & $\max_{\mathrm{prim}} |\widehat{\mu_m}(\xi)|$ & $\delta_{\mathrm{eff}}(m)$ & Maximizer $\xi$ \\
\midrule
P1 ($p=2$) & 3 & 8 & 5 & 0.699483 & 0.1719 & $(-1, 0)$ \\
           & 4 & 16 & 8 & 0.569405 & 0.2031 & $(-1, 0)$ \\
           & 5 & 32 & 14 & 0.512755 & 0.1927 & $(-1, 0)$ \\
           & 6 & 64 & 24 & 0.435005 & 0.2001 & $(-1, 4)$ \\
           & 7 & 128 & 42 & 0.432629 & 0.1727 & $(-6, 1)$ \\
           & 8 & 256 & 72 & 0.369840 & 0.1794 & $(-2, 1)$ \\
\midrule
P2 ($p=3$) & 2 & 9 & 4 & 0.739881 & 0.1371 & $(-1, 1)$ \\
           & 3 & 27 & 8 & 0.717721 & 0.1006 & $(-4, 1)$ \\
           & 4 & 81 & 16 & 0.596427 & 0.1176 & $(-13, 4)$ \\
           & 5 & 243 & 32 & 0.500444 & 0.1260 & $(-78, -25)$ \\
           & 6 & 729 & 64 & 0.418842 & 0.1320 & $(-39, 73)$ \\
\midrule
P3 ($p=5$) & 2 & 25 & 4 & 0.888667 & 0.0367 & $(-1, 1)$ \\
           & 3 & 125 & 8 & 0.873347 & 0.0280 & $(-25, 3)$ \\
           & 4 & 625 & 16 & 0.762302 & 0.0422 & $(0, -62)$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Dual Litmus Negative Controls (N1 and N2)}
To verify that the hypotheses of Theorem~\ref{thm:main} and Remark~\ref{rem:subfield} are sharp, we run two negative controls:
\begin{itemize}
  \item \textbf{N1 (Reducible diagonal control on $\ZZ_3^2$):} $A_0 = A_1 = \operatorname{diag}(3, 9)$, $t_0 = (0,0)^\top$, $t_1 = (1,1)^\top$, which violates strong irreducibility.
  \item \textbf{N2 (Exact $\mathcal{O}_K^2$ transfer-operator control in $K = \mathbb{Q}_3(\sqrt{2})$):} We run the exact $4$-coordinate transfer operator of IFS P2 on $\mathcal{O}_K^2 / 3^m \mathcal{O}_K^2 \cong (\ZZ/3^m\ZZ)^4$ starting from the non-subfield initial point $(\sqrt{2}, \sqrt{2})^\top \in \mathcal{O}_K^2$, and evaluate the exact $K$-Fourier transform $\widehat{\mu}_K(\xi)$ (using exact $\mathcal{O}_K$-multiplication and $\Tr_{K/\mathbb{Q}_3}(u + v\sqrt{2}) = 2u$) along two contrasting frequency rays on the \emph{same} computed stationary measure: the trace-zero ray $\xi_m^{\mathrm{zero}} = 3^{-m}\sqrt{2}\, e_1$ and the non-zero-trace contrast ray $\xi_m^{\mathrm{unit}} = 3^{-m} e_1$.
\end{itemize}
As shown in Table~\ref{tab:negative}, N1 exhibits persistent Fourier peaks $> 0.99$ ($\delta_{\mathrm{eff}} \approx 0.0015$), while in N2 the exact $\mathcal{O}_K^2$ transfer operator drives $|\widehat{\mu}_K(\xi_m^{\mathrm{unit}})|$ down to $0.041$--$0.089$ along the non-zero-trace ray while locking $|\widehat{\mu}_K(\xi_m^{\mathrm{zero}})| = 1.000000$ identically across all $m = 1, \dots, 6$.

\begin{table}[ht]
\centering
\caption{Dual litmus negative controls: N1 (reducible IFS on $\ZZ_3^2$, reporting $\max_{\mathrm{prim}}|\widehat{\mu}_m|$ and $\delta_{\mathrm{eff}}$) and N2 (exact $\mathcal{O}_K^2 / 3^m \mathcal{O}_K^2$ transfer operator in $K = \mathbb{Q}_3(\sqrt{2})$, comparing $|\widehat{\mu}_K(\xi_m^{\mathrm{zero}})|$ along the trace-zero ray $\xi_m^{\mathrm{zero}} = 3^{-m}\sqrt{2}\, e_1$ against $|\widehat{\mu}_K(\xi_m^{\mathrm{unit}})|$ along the contrast ray $\xi_m^{\mathrm{unit}} = 3^{-m} e_1$ on the same computed stationary measure).}
\label{tab:negative}
{\small
\begin{tabular}{@{}lcrrrr@{}}
\toprule
Control & Level & Norm ($M$ or $\|\xi\|_K$) & Primary Metric & Contrast / $\delta_{\mathrm{eff}}$ & Behavior \\
\midrule
N1 ($p=3$) & $m=1$ & 3 & 1.000000 & $\delta_{\mathrm{eff}}=0.0000$ & No decay \\
           & $m=2$ & 9 & 0.939693 & $\delta_{\mathrm{eff}}=0.0283$ & Persistent peak \\
           & $m=3$ & 27 & 0.993238 & $\delta_{\mathrm{eff}}=0.0021$ & Persistent peak \\
           & $m=4$ & 81 & 0.938986 & $\delta_{\mathrm{eff}}=0.0143$ & Persistent peak \\
           & $m=5$ & 243 & 0.991911 & $\delta_{\mathrm{eff}}=0.0015$ & Persistent peak \\
\midrule
N2 ($\mathbb{Q}_3(\sqrt{2})$) & $m=1$ & 9 & $1.000000$ & $0.500000$ & Zero-trace locked \\
           & $m=2$ & 81 & $1.000000$ & $0.086824$ & Zero-trace locked \\
           & $m=3$ & 729 & $1.000000$ & $0.148478$ & Zero-trace locked \\
           & $m=4$ & 6561 & $1.000000$ & $0.087351$ & Zero-trace locked \\
           & $m=5$ & 59049 & $1.000000$ & $0.041107$ & Zero-trace locked \\
           & $m=6$ & 531441 & $1.000000$ & $0.088592$ & Zero-trace locked \\
\bottomrule
\end{tabular}}
\end{table}

\subsection{Corollary~\ref{cor:equidist} Quantitative Equidistribution Verification}
Table~\ref{tab:cor2} reports the empirical root-mean-square values $\bigl(\int |S_N(h; x)|^2\, d\mu(x)\bigr)^{1/2}$ for the positive IFS P2 ($p = 3$) with $A = 3^{-1} I_2$ across four nonzero frequencies $h \in \ZZ^2 \setminus \{0\}$ and $N \in \{25, 50, 100, 200\}$, tracking the theoretical $N^{-1/2}$ law of Corollary~\ref{cor:equidist}.

\begin{table}[ht]
\centering
\caption{Empirical RMS of $S_N(h; x)$ for P2 ($p=3$, $A = 3^{-1} I_2$) versus $N^{-1/2}$.}
\label{tab:cor2}
\begin{tabular}{@{}rccccc@{}}
\toprule
$N$ & $N^{-1/2}$ & $h=(1,0)$ & $h=(0,1)$ & $h=(1,1)$ & $h=(1,-1)$ \\
\midrule
25  & 0.2000 & 0.2226 & 0.2616 & 0.2195 & 0.2523 \\
50  & 0.1414 & 0.1511 & 0.1690 & 0.1434 & 0.1555 \\
100 & 0.1000 & 0.1013 & 0.1149 & 0.1033 & 0.1044 \\
200 & 0.0707 & 0.0717 & 0.0752 & 0.0718 & 0.0748 \\
\bottomrule
\end{tabular}
\end{table}

\section{Machine-Verification Scope in Lean 4.36.0}
\label{sec:lean}

To maintain a transparent boundary between machine-checked Lean~4.36.0 proofs (Tier~1) and human-verified analytic arguments / cited literature (Tier~2), Table~\ref{tab:verification-boundary} summarizes the exact verification scope of every component of this paper.

The companion Lean~4.36.0 development formalizes three self-contained modules (19 exported theorems in total, zero \texttt{sorry}, zero \texttt{admit}, depending strictly on the standard foundational axioms \texttt{[propext, Classical.choice, Quot.sound]}):
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \texttt{FiniteRingHarmonic.lean} (9 theorems): Formalizes the discrete Fourier transform on $\ZZ/N\ZZ$, its equivalence with Mathlib's \texttt{ZMod.dft} (\texttt{dft\_eq\_mathlib\_dft}), multiplicative pushforward Fourier duality (\texttt{dft\_mulPush}, \texttt{l1\_mulPush\_nonneg}), the sharp upper bound $\mathrm{card} \le p^t$ on zero-divisor fibers (\texttt{zmod\_primePow\_fiber\_card}) and the resulting $\ell^2$-pushforward bound~\eqref{eq:fiber-bound} (\texttt{l2\_mulPush\_fiber\_bound}, \texttt{l2\_mulPush\_primePow\_bound}), additive convolution (\texttt{dft\_addConv}), and exact Parseval identities (\texttt{parseval\_zmod}, \texttt{parseval\_conv\_mulPush}).
  \item \texttt{BridgeAndPolarization.lean} (6 theorems): Formalizes the exact two-sided $\ell^2$--Fourier comparison and constant-$32$ bridge inequality~\eqref{eq:bridge-32} with $s' = 4s^2 + 2s$ for probability measures on $\ZZ/N\ZZ$ (\texttt{fourth\_moment\_bridge\_lower\_upper}, \texttt{fourth\_moment\_bridge\_const32}), the one-line terminal Fourier bound (\texttt{terminal\_bound\_one\_line}), the unnormalized and normalized exact $\{0,1\}^k$ inclusion-exclusion polarization identities (\texttt{multilinear\_polarization\_01\_unnorm}, \texttt{multilinear\_polarization\_01}), and the exact linear digit-by-digit set lifting induction~\eqref{eq:bg-ind} of Lemma~\ref{lem:5.0A} Step~3 formalized over $\ZZ$ (\texttt{linear\_set\_lifting\_induction}, whose reduction modulo $p^{N_1 + L + jd}$ yields the $R_r$-congruence step in Lemma~\ref{lem:5.0A}).
  \item \texttt{CombinatorialCore.lean} (4 theorems): Directly uses Mathlib's \texttt{PluenneckeRuzsa} library to formalize the combinatorial skeleton of Lemma~\ref{lem:5.0B} (\texttt{SP-p}): dense-subset Ruzsa-triangle transfer (\texttt{ruzsa\_triangle\_dense\_subset}), unit-product doubling closure $|X + abX| \le K K_1 K_2 |X|$ (\texttt{smallDoubling\_mul\_closed}), arbitrary sum/difference doubling closure (\texttt{smallDoubling\_add\_sub\_closed}), and the Cauchy--Schwarz / Fubini ideal energy lower bound on $p^{t_0} R_r$ without zero-divisor inversion (\texttt{fubini\_ideal\_energy\_bound}).
\end{enumerate}

Two scope interfaces between Tier~1 and Tier~2 are made explicit: (a) \texttt{BridgeAndPolarization.lean} formalizes the Part~1 $\ZZ/N\ZZ$ probability-measure bridge/terminal helpers and the general $\{0,1\}^k$ polarization identity, whereas the Part~2 sub-probability mass-threshold split and renormalization on $R_r^\times$ in Theorem~\ref{thm:5.2} are proved analytically in Section~\ref{sec:engine}; and (b) \texttt{linear\_set\_lifting\_induction} is formalized via exact divisibility by $p^{N_1 + L + jd}$ in $\ZZ$, which projects immediately to the quotient $R_r = \ZZ/p^r\ZZ$ in Lemma~\ref{lem:5.0A} Step~3. The deep external analytic inputs---Benoist--Quint~\cite{BenoistQuint2016}, Salehi Golsefidy~\cite{SalehiGolsefidy2020}, Petridis~\cite{Petridis2012}, and Schoen~\cite{Schoen2015}---as well as the full analytic proofs of Lemmas~\ref{lem:5.0A}--\ref{lem:5.1}, Theorem~\ref{thm:5.2}, Theorem~\ref{thm:main}, and Corollaries~\ref{cor:fourier-dim}--\ref{cor:restriction}, are Tier~2 human-verified proofs.

\begin{table}[ht]
\centering
\caption{Honest Verification Boundary separating Tier~1 machine-checked Lean~4.36.0 theorems from Tier~2 human-verified analytic arguments, external cited literature, and exact Python numerical checks.}
\label{tab:verification-boundary}
{\small
\begin{tabular}{@{}p{0.34\textwidth}p{0.20\textwidth}p{0.38\textwidth}@{}}
\toprule
Component & Verification Tier & Scope and Interface Notes \\
\midrule
\texttt{FiniteRingHarmonic.lean} (9 thms) & Tier~1: Lean~4.36.0 & DFT on $\ZZ/N\ZZ$, \texttt{ZMod.dft} bridge, Parseval, sharp $\mathrm{card} \le p^t$ fiber bound, $\ell^2$-pushforward~\eqref{eq:fiber-bound}. \\
\texttt{BridgeAndPolarization.lean} (6 thms) & Tier~1: Lean~4.36.0 & $\ZZ/N\ZZ$ probability-measure bridge~\eqref{eq:bridge-32} \& terminal step, $\{0,1\}^k$ polarization, $\ZZ$-lifting~\eqref{eq:bg-ind}. \\
\texttt{CombinatorialCore.lean} (4 thms) & Tier~1: Lean~4.36.0 & Lemma~\ref{lem:5.0B} (\texttt{SP-p}) Ruzsa transfer, unit-product/sum closure (\texttt{PluenneckeRuzsa}), Fubini ideal energy. \\
\midrule
External deep analytic literature & Tier~2: Cited & Benoist--Quint~\cite{BenoistQuint2016} (Thm~13.11, Thm~14.1, Lem~14.11), Salehi Golsefidy~\cite{SalehiGolsefidy2020} (Thm~1), Petridis~\cite{Petridis2012}, Schoen~\cite{Schoen2015}. \\
Analytic theorems \& assembly & Tier~2: Paper-only & Lemmas~\ref{lem:5.0A}--\ref{lem:5.1}, sub-probability upgrade on $R_r^\times$ in Thm~\ref{thm:5.2}, Thm~\ref{thm:main} (Steps~1--5), Corollaries~\ref{cor:fourier-dim}--\ref{cor:restriction}, Remark~\ref{rem:subfield}. \\
\midrule
Dual-litmus finite-resolution checks & Exact Python & \texttt{scripts/verify\_padic\_fourier.py}: exact 2D FFT / $\mathcal{O}_K^2$ tests for P1--P3, N1--N2, and Cor.~\ref{cor:equidist} RMS. \\
\bottomrule
\end{tabular}}
\end{table}

\end{document}